\documentclass[a4paper,12pt]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage{enumitem}
\usepackage{authblk}

\usepackage{needspace}
\usepackage{tikz} 
\usepackage[hidelinks]{hyperref}
\theoremstyle{definition}
\newtheorem{problem}{Problem}
\hypersetup{pdftitle={The minimum size of a Hamiltonian graph of prescribed diameter and order},
	pdfauthor={Kun Cheng, Xingzhi Zhan, Leilei Zhang}}
\setlist{nosep,leftmargin=2.2em}
\newtheorem{theorem}{Theorem}
\newtheorem{conjecture}{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\email}[1]{\href{mailto:#1}{\mbox{\textsf{#1}}}}

\title{\bfseries The minimum size of a Hamiltonian graph\\[2pt]of prescribed diameter and order \thanks{%
		X. Zhan was supported by NSFC Grant No.~12271170 and by Grant No.~22DZ2229014 from the Science and Technology Commission of Shanghai Municipality.
		L. Zhang was supported by JSPS KAKENHI Grant Number 25KF0036, the National Natural Science Foundation of China Grant Number 12571365, the NSF of Hubei Province, China Grant Number 2025AFB309, the China Postdoctoral Science Foundation Grant Number 2025M773113, and the Fundamental Research Funds for the Central Universities, Central China Normal University Grant Number CCNU24XJ026.\par
		\noindent\textit{Email addresses.} \email{chengkunmath@163.com} (K.~Cheng), \email{zhan@math.ecnu.edu.cn} (X.~Zhan),\newline
		\email{mathdzhang@163.com} (L.~Zhang).}}
\author[1]{Kun Cheng}
\author[1]{Xingzhi Zhan}
\author[2]{Leilei Zhang \thanks{Corresponding author.}}
\affil[1]{Department of Mathematics, East China Normal University, Shanghai 200241, China}
\affil[2]{School of Mathematics and Statistics,  Central China Normal University, Wuhan 430079, China}

\date{}

\begin{document}
	\maketitle
	\vspace{-2.71828em}
	\begin{abstract}
		Let $f(d,n)$ denote the minimum size of a Hamiltonian graph of order $n$ and diameter $d$. Equivalently, one may ask how many chords must be added to an $n$-cycle to reduce its diameter to $d$. Since a Hamilton cycle has $n$ edges, the minimum number of such chords is $f(d,n)-n$. We first prove that $f(3,n)=2n-9$ for $n\ge 2905$, which disproves a conjecture posed by Grigorescu in 2003. We then determine $f(d,n)$ for all $n\ge5000000$ and every $d$ with $4\le d\le\lfloor n/2\rfloor$.  Finally, we pose two open problems.
	\end{abstract}
	
	
	\section{Introduction}
	
	Let $G$ be a finite simple graph. The \emph{order} and \emph{size} of $G$ are the numbers of its vertices and edges, respectively. A graph is Hamiltonian if it contains a cycle through all its vertices. For a connected graph $G$, the eccentricity of a vertex is its greatest distance from any vertex of $G$. The minimum and maximum eccentricities are the radius and diameter of $G$, respectively.
	
	For $n\ge3$ and $1\le d\le\lfloor n/2\rfloor$, let $f(d,n)$ denote
	the minimum size of a Hamiltonian graph of order $n$ and diameter $d$.
	A graph attaining this minimum is called \emph{extremal}.
	Since every edge outside a fixed Hamilton cycle is a chord,
	$f(d,n)-n$ is the minimum number of chords that must be added to
	the cycle $C_n$ to reduce its diameter to $d$.
	As we shall show in Section~\ref{sec:large}, the minimum remains
	unchanged if the diameter is required to be at most $d$.
	Clearly, $f(1,n)=\binom{n}{2}$ and
	$f(\lfloor n/2\rfloor,n)=n$.
	
	For $d=2$, Alon, Gy\'arf\'as and Ruszink\'o~\cite[Corollary~2.2]{AGR}
	proved that $f(2,n)=2n-3$ for all sufficiently large $n$.
	They also constructed a Hamiltonian graph of order $11$,
	size $18$ and diameter two.
	Subsequently, Grigorescu~\cite[Theorem~2]{G} proved that
	$f(2,n)=2n-3$ for every $n\ge12$.
	Thus the lower bound $12$ on $n$ is best possible.
	
	For $d=3$, Alon, Gy\'arf\'as and Ruszink\'o~\cite[Corollary~2.4]{AGR}
	proved that $2n-100\le f(3,n)\le2n-6$ for all sufficiently large $n$
	and conjectured that the upper bound is sharp.
	Later, Grigorescu~\cite[Theorem~5]{G} improved these bounds to
	\[
	2n-59\le f(3,n)\le2n-8
	\]
	for $n\ge12$ and proposed the following conjecture.
	
	\begin{conjecture}[Grigorescu~\cite{G}]
		For every $n\ge12$, we have $f(3,n)=2n-8$.
	\end{conjecture}
	
	Our first construction disproves this conjecture.
	
	\begin{lemma}\label{lem:upper}
		For every integer $n\ge14$, we have $f(3,n)\le 2n-9$.
	\end{lemma}
	
	We next prove that $f(3,n)\ge2n-9$ for $n\ge2905$. Combining this lower bound with our construction, we obtain
	the following theorem.
	\begin{theorem}\label{thm:three}
		$f(3,n)=2n-9$ for $n\ge2905$.
	\end{theorem}
	
	For larger diameters the answer depends on the parity of $d$. In the next theorem the same lower bound on $n$ works for every admissible $d$.
	
	\begin{theorem}\label{thm:large}
		\itshape
		For every $n\ge 5\,000\,000$ and $4\le d\le\lfloor n/2\rfloor$,
		\[
		f(d,n)-n=
		\begin{cases}
			0, & 2d\le n\le2d+1,\\[3pt]
			2, & 2d+2\le n\le4d-2,\\[3pt]
			3, & 4d-1\le n\le4d,\\[6pt]
			\displaystyle \min\left\{\left\lceil\frac{n-d-1}{d-1}\right\rceil,\,
			2\left\lceil\frac{n-2d-2}{2d-4}\right\rceil\right\},
			& n>4d,\ d\ \text{even},\\[9pt]
			\displaystyle \min\left\{\left\lceil\frac{n-d-6}{d-2}\right\rceil,\,
			2\left\lceil\frac{n-2d-2}{2d-4}\right\rceil\right\},
			& n>4d,\ d\ \text{odd}.
		\end{cases}
		\]
	\end{theorem}
	
	For example, when $n\ge5000000$, the formulas for diameters four and five are
	$f(4,n)=n+\lceil(n-5)/3\rceil$ and $f(5,n)=n+\lceil(n-12)/6\rceil+\lceil(n-14)/6\rceil$.
	
	The proofs use different features of a Hamilton cycle. For diameter three, deleting a vertex of eccentricity two leaves a Hamilton path whose ends lie in the neighborhood of the deleted vertex. We first bound the number of edges outside such a path. We then apply the bound after deleting several vertices. In a graph with at most $2n-10$ edges, we find a set of at most $28$ vertices that meets all but a bounded number of chords. Counting the other ends in cyclic order leads to $n\le2\,904$.
	
	For $d\ge4$ we fix the number $k$ of chords and bound the order of the cycle. When $k\ge2\,000$, we find repeated sequences of equally spaced chord ends. For small diameters we do this by covering most of the cycle with balls of radius $\lfloor d/2\rfloor$. For larger diameters we use a shortest path forest rooted at the ends of a longest gap between chord ends. When $k<2\,000$, the order hypothesis forces $d$ to be large. We then obtain four possible arrangements of the long gaps, using a metric multigraph for $k<200$ and the same shortest path forest for $200\le k<2\,000$. Section~\ref{sec:tools} contains the main lemmas. We prove Theorem~\ref{thm:three} in Section~\ref{sec:three} and Theorems~\ref{thm:large} and~\ref{thm:construct} in Section~\ref{sec:large}.
	
	\section{Main lemmas}\label{sec:tools}
	
	The next theorem gives constructions for every admissible order, including those below the threshold in Theorem~\ref{thm:large}.
	
	\begin{theorem}\label{thm:construct}
		Let $d\ge4$ and $n\ge2d$. Let $k$ be the right-hand side of the formula in Theorem~\ref{thm:large}, even when $n<5\,000\,000$. One can add exactly $k$ chords to $C_n$ so that the resulting graph has diameter $d$. For $k=2,3$ the chords can form a matching. For $k\ge4$ the chords and their ends can form the following graphs.
		\begin{enumerate}
			\item[(i)] If $d$ is even and $n\le(d-1)k+d+1$, take a star with $k$ edges.
			\item[(ii)] If \textup{(i)} does not apply and $k$ is even, take two disjoint stars with $k/2$ edges each.
			\item[(iii)] If $d$ and $k$ are odd, take two disjoint stars with $(k-1)/2$ edges each and join two leaves of one star.
		\end{enumerate}
		In each case, two vertices together meet all but at most one chord. The resulting graph is extremal whenever $n\le4d$ or $n\ge5000000$.
	\end{theorem}
	
	For a graph $J$, let $e(J)=|E(J)|$ and let $N_J(v)$ be the set of neighbors of $v$. We denote the distance between $u$ and $v$ by $\dist_J(u,v)$. We omit the subscript when the graph is clear. A path is \emph{short} if it has length at most three. A \emph{linear forest} is a disjoint union of paths, where an isolated vertex counts as an endpoint. A set $S$ dominates a disjoint set $T$ if each vertex of $T$ has a neighbor in $S$.
	
	The next lemma bounds the number of edges outside a spanning linear forest. The second bound is useful when several vertices are deleted from a Hamilton cycle.
	
	\begin{lemma}\label{dthree:path}
		Let $P$ be a spanning linear forest of a graph $J$, and let $S\subseteq V(J)$ contain all endpoints of $P$. Suppose that $S$ dominates $T=V(J)\setminus S$ and that any two vertices of $T$ have distance at most three in $J$. Then $e(J)-e(P)\ge |T|-6$.
		
		If $Z\subseteq S$ and each vertex of $T$ of degree at most three in $J$ has two neighbors in $S$ or a neighbor in $Z$, then $e(J)-e(P)\ge |T|-3-|Z|$.
	\end{lemma}
	
	\begin{proof}
		It suffices to consider a Hamilton path $P$. Indeed, join the paths of $P$ end to end, adding an edge to $J$ whenever necessary. Since all new edges join vertices of $S$, degrees in $T$ do not change. Neither the distances in $J$ nor $e(J)-e(P)$ increase.
		
		We shall bound $\kappa=|T|-e(H)$, where $H=J-E(P)$. We call the edges of $H$ chords and a component of $H$ \emph{pure} if it lies in $T$. Let $t$ be the number of pure trees, including isolated vertices. Since every vertex of a pure component has a neighbor in $S$ but no chord to $S$, at least one of its two neighbors on $P$ belongs to $S$. In particular, no three consecutive vertices of $P$ lie in pure components.
		
		Fix all chords of each pure tree. In any other pure component fix a spanning tree and one more edge. Direct the unique cycle of this subgraph cyclically and the branches away from it. In a component meeting $S$, start with all its vertices in $S$ and reach each new vertex by one fixed chord directed toward it. Thus every vertex of $T$ outside the pure trees receives one fixed chord. As each pure tree has one fewer edge than vertices, the number of fixed chords is $|T|-t$. The remaining $q=t-\kappa$ chords are called free. Since $\kappa\le t$, we may assume that $t\ge4$.
		
		We first choose representatives in the pure trees. In a singleton we choose its only vertex. In a tree of diameter one or at least three we choose the ends of a longest path. In a star, by which we mean a tree of diameter two, fix two leaves as candidates. We choose one of them if the center has a representative next to it on $P$, and both otherwise.
		
		To justify this choice, draw an arrow $A\to B$ between stars if the center of $A$ is next on $P$ to a candidate of $B$. Its own leaves are chord neighbors, and it has at most one path neighbor in $T$. Thus there is no loop and every outdegree is at most one. Following arrows leads either to a directed cycle or to a star of outdegree zero. On a cycle choose at each star the leaf required by its predecessor. At a star of outdegree zero the rule depends only on choices outside the stars. We can now work backwards along the arrows, making the choice at $A$ once that at $B$ is known.
		
		Let $X$ consist of the $k$ representatives. Of the $t$ trees, $k-t$ supply two representatives each and $2t-k$ supply one each. For $v\in V(J)$ let $w(v)=|N_P(v)\cap X|$ and let $W=\sum_{v\in T}w(v)$. Since each representative has at most one path neighbor in $T$, we have $W\le k$. We prove
		\begin{equation}\label{dthree:count}
			\binom{k}{2}-(k-t)\le 6(k-t)+(2t-k)-1+2W+4q .
		\end{equation}
		
		The left side counts pairs from different trees. Following Alon, Gy\'arf\'as and Ruszink\'o~\cite[proof of Theorem~2.3]{AGR}, call a path of length three with a middle chord \emph{essential}. For each pair choose a path of length at most three, preferring a nonessential path whenever possible. We count the pairs according to these paths.
		
		For a middle chord outside the pure trees both outer edges lie on $P$, since chords at representatives stay in their trees. Each end has at most two path neighbors. Thus a free chord serves at most four pairs and a fixed chord directed into $v$ at most $2w(v)$.
		
		For the nonessential paths, mark each representative with cost zero and its chord neighbor, if any, with cost one. Label each mark by the representative that gives rise to it. Removing end chords from a nonessential path leaves a nonempty segment of $P$ whose end marks identify the pair. For an upper bound, count all choices of end marks for which the length plus both costs is at most three, even within one tree. A marked position has type $(a,b)$ if it has $a$ marks of cost zero and $b$ of cost one. Besides $(1,0),(0,1)$ only $(0,2)$ at a star center and $(1,1)$ in a two-vertex tree are possible.
		
		Two positions of types $(a,b),(c,d)$ contribute $(a+b)(c+d)$, $ac+ad+bc$ or $ac$ at distances one, two or three, respectively. At distance one we shall count $2ac+ad+bc$ units later, within the pure trees. The remaining term is $bd-ac$ and may be negative.
		
		All marks lie in pure trees. Thus each maximal run of marked vertices, called a block, has order one or two. Since consecutive blocks are at distance at least two on $P$, only successive blocks can contribute a pair between blocks. At either end of a block allow $a+b+z$ units, where $(a,b)$ is its type and $z$ is the first coordinate at the other vertex of the block, or zero for a one-vertex block. For facing ends use $z,z'$ for these extra terms. Only cost-zero marks can reach past a facing end, at distance three. Hence the gap contributes at most
		\[
		a(c+d+z')+(b+z)c\le (a+b+z)+(c+d+z')-1 .
		\]
		The difference is $(1-a)(c+d+z'-1)+(b+z)(1-c)\ge0$. With $h$ blocks there are $h-1$ gaps, and the two outer ends each have allowance at least one. Hence from the sum of all end allowances we deduct one per block and one more overall.
		
		A one-vertex block thus contributes $2(a+b)-1$. For a two-vertex block, adding the internal term $bd-ac$ to the allowances and subtracting one yields
		\[
		[2(a+b)-1]+[2(c+d)-1]-R,\qquad R=ac-(b-1)(d-1).
		\]
		
		Call a vertex of a pure tree a contact if it has a representative next to it on $P$. That representative is unique. At each contact count one unit for each representative in its tree at tree distance at most two. Two adjacent representatives each count themselves at distance zero, restoring $2ac$. At distance one a cost-one mark faces a representative, restoring $ad+bc$. Distance two covers essential paths with an outer chord, since two consecutive chords stay in one tree. Since a path of three chords stays in one component of $H$, the remaining essential paths with a middle chord in this tree have both outer edges on $P$. Each uses an edge between contacts, which can serve at most one pair.
		
		Each contact accounts for one unit of $W$. For a pure tree with $j$ contacts, \eqref{dthree:count} allows $2j$ units from $2W$ plus one or six according as the tree supplies one or two representatives. We include the terms $2(a+b)-1$ for the marked positions in the totals below.
		
		A singleton costs $1+j$. A star with one representative contributes two for its marks. Its center is a contact, so $j\ge1$. The contacts cost $j$ and the forest on them has at most $j-1$ edges. Thus the total is at most $1+2j$. A star with two representatives contributes $1+1+3=5$ for its marks. Its center is not a contact, so no edge joins contacts and the cost is at most $5+2j$. The only negative value of $R$ is $-1$ for two adjacent centers of type $(0,2)$. As these pairs are disjoint, charging half a unit to each center still leaves a strict bound.
		
		A tree of diameter at least three contributes four for its marks. At most two vertices are within tree distance two of both representatives. For diameter three these are the two internal vertices of the path, for diameter four only the middle vertex, and for larger diameter none. For $j>0$ the cost is therefore at most $4+(j+2)+(j-1)=5+2j$, and for $j=0$ it is four.
		
		A two-vertex tree contributes six for its marks. Its contacts cost $2j$, and its edge can serve one more pair only if both ends are contacts. Each such contact belongs to a block of types $(1,1),(1,d)$ with $R=1$. Each block has at most two contacts of this kind. Thus $R$ covers half a unit for each, enough for the extra pair. This proves \eqref{dthree:count}.
		
		Substituting $q=t-\kappa$ and rearranging \eqref{dthree:count}, we obtain
		\begin{equation}\label{dthree:balance}
			\frac{(k-6)(k-7)}2+t+4\kappa\le20+2W .
		\end{equation}
		First suppose the additional hypothesis on $Z$ holds. Each representative counted in $W$ has degree at most three and just one neighbor in $S$, along $P$. That neighbor lies in $Z$, so $W\le2|Z|$. If $\kappa\ge4+|Z|$, then $(k-6)(k-7)/2+t\le4$ by \eqref{dthree:balance}. Since $t\ge\kappa$, this forces $t=\kappa=4$, $k\in\{6,7\}$ and $q=|Z|=W=0$. Since $W=0$, no center is next to a representative. Each nontrivial pure tree supplies two representatives, so $k<2t$ forces a singleton. No essential path can serve a pair, since there is no free chord and $W=0$. The nearest marked position on each side of the singleton is at least two steps away. Reaching a farther mark would require a third step to a cost-zero mark next to a vertex of $T$, contrary to $W=0$. Each marked position belongs to one tree, so the singleton reaches at most two of the other three trees, a contradiction.
		
		For the first bound use $W\le k$ in \eqref{dthree:balance}. Then
		\[
		\frac{(k-8)(k-9)}2+t+4\kappa\le35 .
		\]
		If $\kappa\ge7$, then $t\ge\kappa$ forces $t=\kappa=7$, $k\in\{8,9\}$ and equality throughout. In particular $q=0$ and $W=k$. For every valid choice of representatives, equality forces all counted choices of a segment and a mark at each of its ends to represent distinct pairs from different trees. Every unit counted at a contact must also be used. Thus no pure tree has diameter at least three and every star supplies one leaf. The $k-7$ trees with two representatives are single edges. Both outer allowances equal one and every gap between blocks has length at most three, since a longer gap contributes zero while its bound is positive.
		
		No singleton can be a contact, since it would save one unit. A contact in a two-vertex tree requires the other position of its block to be in another two-vertex tree, or part of $R=1$ would be unused. Also both ends of its tree must be contacts and the edge must serve a pair between their path neighbors. With at most two such trees, these neighbors would lie in the same tree, which is impossible.
		
		We next rule out stars. A star center cannot be next to the chosen leaf of another star. Otherwise switch that leaf and select both candidates at the first star. Only its center loses a neighboring representative, since a leaf has at most one path neighbor in $T$. This valid choice makes the count strict. Thus each center is next to a singleton or an end of a single edge, and we may choose any leaf independently in each star. Leaves of the same star cannot be adjacent on $P$, since choosing one would make the other a contact counting a pair within its own tree.
		
		Only the choice of leaves varies. Call all other marks fixed. No leaf can be next to a fixed mark, by the restrictions on contacts and centers. When omitting a leaf, we may avoid its only possible marked neighbor, a leaf of another star. The leaf and its two neighbors are then unmarked, so these three positions cannot lie between marks. Thus each leaf lies outside the interval of fixed marks, and no two leaves of one star lie on the same side, as we could choose the farther one and omit the nearer. Each star therefore has one leaf on either side. If there were two stars, choose just these two on the left. Their leaves cannot be adjacent, since the outer allowance is one. Switching the inner leaf to the right now leaves three unmarked positions between marks, again impossible.
		
		For a pair served by a directed middle chord $u\to v$, direct the pair from the path neighbor of $u$ to that of $v$. Equality in $2w(v)$ requires both path neighbors of $u$ to send to every representative next to $v$.
		
		If there is a star, choose its left leaf $x$. Switching to its right leaf $y$ shows that the first fixed mark has left allowance one. Thus the gap from $x$ to that mark serves at most one pair. Also $x$ cannot send a pair, since the switch removes one sender while preserving the receiver, contrary to equality in $2w(v)$. It receives at most two pairs, since its unique path neighbor in $T$ has at most one incoming chord. Through the center it reaches at most three representatives. The path neighbor of the center in $T$ is a representative with at most one chord neighbor and no adjacent representative on $P$. The path neighbor of the center in $S$ reaches at most one more, since no chord joins $S$ to a pure tree. The leaf $y$ reaches no other representative in one step. This accounts for at most six partners, but $x$ needs $k-1\ge7$.
		
		Thus every pure tree is a singleton or a single edge. Their representatives are pairwise nonadjacent on $P$. Since $W=k$, each representative has a path neighbor in $T$. It is not in a pure tree, as there are no contacts. Hence it receives one fixed chord. By equality in the directed chord bounds each representative receives exactly two pairs. Let $x,y$ be the first two representatives. The outer allowance one makes $x$ a singleton. Let $\epsilon$ be one if $y$ has a chord neighbor, and zero otherwise. By equality the first gap serves $1+\epsilon$ pairs at $x$, and $y$ has at least two nonessential partners, one on each side. After excluding pairs within one tree and the two received pairs, $x$ sends $(k-1)-(1+\epsilon)-2=k-4-\epsilon$ pairs and $y$ sends at most $(k-1-\epsilon)-2-2=k-5-\epsilon$. Yet every pair sent by $x$ is accompanied by one from $y$ to the same receiver, since they are the two path neighbors of the tail and $x$ is the first representative. This contradiction proves the first bound.
	\end{proof}
	
	The remaining lemmas concern cycles with added chords. Throughout their proofs, distances and lengths are measured in edges unless positive edge lengths are specified. For integers $k\ge0$ and $d\ge1$, denote by $M_k(d)$ the largest order of a cycle with at most $k$ added chords and diameter at most $d$. We fix a Hamilton cycle $C$ and call the ends of the chords \emph{marks}. A \emph{gap} is a path on $C$ from one mark to the next. Its length is its number of edges. When there is a chord, the gap lengths sum to the order of the graph. Each length is at most $2d$, since a vertex $d+1$ steps from the first end of a longer gap would be at distance greater than $d$ from that end. There are at most $2k$ gaps, so the maximum is finite. With no chords, $M_0(d)=2d+1$.
	
	We may regard each gap as a single edge of the same length and each chord as an edge of length one. This preserves all distances between marks. We also use \emph{metric multigraphs}, in which each edge is a closed interval of positive length, with its ends identified with the incident vertices. Distance is measured along the edges, and the diameter takes all points of these intervals into account. Loops and parallel edges are allowed.
	
	\begin{lemma}\label{gaptest}
		For a positive integer $d$, a cycle with at least one added chord has diameter at most $d$ if and only if every gap $ab$ of length $s$ satisfies $s+\dist(a,b)\le2d+1$ and every two distinct gaps $ab,ce$ of lengths $s,t$ satisfy
		\begin{equation}\label{pair}
			s+t+\min\{u,v\}\le 2d+1+\varepsilon,
		\end{equation}
		where $u=\dist(a,c)+\dist(b,e)$, $v=\dist(a,e)+\dist(b,c)$, and $\varepsilon=1$ if $u=v$ and $t+\dist(a,e)-\dist(a,c)$ is odd, and $\varepsilon=0$ otherwise.
		For a connected metric multigraph and real $d>0$, the same criterion applies to all edges with both right sides replaced by $2d$.
	\end{lemma}
	
	\begin{proof}
		Two vertices at separation $j$ along $ab$ can use the intervening path or leave the gap through its ends. Their distance is $\min\{j,s-j+\dist(a,b)\}$. Since $\dist(a,b)\le s$, its maximum over integer $j$ is $\lfloor(s+\dist(a,b))/2\rfloor$.
		
		For a vertex $z$ on $ce$, the two routes from the vertex at position $j$ on $ab$ have lengths $j+\dist(a,z)$ and $s-j+\dist(b,z)$. By the triangle inequality the two expressions agree at a point of $[0,s]$. Maximizing their minimum over integer $j$ yields $\lfloor(s+\dist(a,z)+\dist(b,z))/2\rfloor$.
		
		It remains to maximize $\dist(a,z)+\dist(b,z)$. If $z$ is at position $i$ from $c$, then for $x=a,b$ we have
		$\dist(x,z)=\min\{\dist(x,c)+i,\dist(x,e)+t-i\}$.
		The two expressions agree at $i_x=(t+\dist(x,e)-\dist(x,c))/2$. Between $i_a$ and $i_b$ the sum is constant and equal to $t+\min\{u,v\}$. On either side it decreases by two per unit of distance from this interval. Since $i_a,i_b$ are integers or half-integers, the maximum over integer positions drops by one precisely when $i_a=i_b$ is a nonintegral half-integer. This is exactly the case $\varepsilon=1$. For real points the same calculation needs no rounding.
	\end{proof}
	
	We refer to the conditions in Lemma~\ref{gaptest} as the \emph{gap test}. In \eqref{pair}, $u$ and $v$ are the costs of the two matchings of the ends of one gap to the ends of the other.
	
	The next lemma bounds the order of a cycle with an odd number of chords. We use the case $j=3$ to locate the first order at which at least four chords are necessary.
	
	\begin{lemma}\label{odd}
		If $j\ge3$ is odd and $d\ge3$, then $M_j(d)\le(j+1)d$. Moreover, $M_3(d)=4d$.
	\end{lemma}
	
	\begin{proof}
		Let $B=j+1$. Suppose that the order is at least $Bd+1$. Contracting a cycle edge preserves a Hamilton cycle and cannot increase the diameter or the number of chords. After suppressing loops and duplicate edges, we may therefore assume that the order is $Bd+1$. Add chords if necessary to have exactly $j$. Orient $C$ consistently and the other edges arbitrarily. The real cycle space, that is, the space of real edge vectors with zero net flow at every vertex, has dimension $j+1=B$.
		
		We shall construct an ordered basis of this space and move it continuously to a cyclic permutation of itself. Since $B$ is even, this will contradict the change of sign of the determinant.
		
		Partition $C$ into $B$ consecutive arcs $A_1,\ldots,A_B$, one of length $d+1$ and the others of length $d$. Write $|A_i|=|E(A_i)|$ for the length of $A_i$. For each starting vertex fix a shortest path to the vertex $d+1$ steps ahead. Both cycle routes have length greater than $d$, so the shortest path uses a chord and at most $d-1$ cycle edges. From the forward segment of length $d+1$ at the start of $A_i$, subtract this shortest path as an oriented edge vector. Denote the resulting circulation by $X_i$.
		
		For the long arc let $Y_i$ be the shortest path itself. For a short arc append to that path a backward step along the first edge of the next arc. Then $X_i=A_i-Y_i$ and $\|Y_i\|_C\le d$, where $\|z\|_C=\sum_{e\in E(C)}|z_e|$. Since the arcs are edge-disjoint, any relation $\sum_i a_iX_i=0$ implies
		\[
		d\sum_i|a_i|\le\sum_i|a_i|\,|A_i|
		=\Big\|\sum_i a_i A_i\Big\|_C
		=\Big\|\sum_i a_i Y_i\Big\|_C
		\le\sum_i|a_i|\|Y_i\|_C\le d\sum_i|a_i|.
		\]
		Equality in the first inequality forces the long arc to have coefficient zero. Equality in the last two inequalities rules out cancellation on any cycle edge, even within an adjusted path with nonzero coefficient. Thus a nonzero coefficient on a short arc forces a nonzero coefficient on the next arc, since the backward step uses its first edge. Continuing to the long arc gives a contradiction. Hence the $X_i$ form a basis.
		
		Move the starting vertex of the long arc forward by one step. Its predecessor becomes long and its old vector already has the required form. For the shortened arc, the old vector is the new arc minus the old shortest path with a backward step along the last edge of the new long arc. Interpolate linearly between this adjusted path and the adjusted path for the new start. Both have the same boundary and cycle norm at most $d$. Thus the displayed inequalities still hold. While the old adjustment has positive weight, its backward step forces a nonzero coefficient on the new long arc if the shortened arc has nonzero coefficient. Indeed equality rules out cancellation also within the convex combination. At the other endpoint the previous forward argument applies. In either case every coefficient vanishes. The determinant in fixed coordinates therefore keeps its sign.
		
		At each step the boundary preceding the one just moved is next. In $Bd+1$ steps every boundary moves $d$ times and the first moves once more. Each boundary is now at the original position of its successor. Since the shortest paths were fixed by their starting vertices, the ordered basis has undergone a cyclic permutation. Since $B$ is even, this permutation reverses the determinant sign, a contradiction.
		
		For the reverse inequality when $j=3$, we use a slight change to the construction in~\cite[Theorem~3.3]{WX}. Number the vertices of $C_{4d}$ from $0$ to $4d-1$ and join $0,2,d+1$ to their antipodes. The successive gap lengths are $2,d-1,d-1$, repeated twice. For $x,y$ at cycle distance greater than $d$, let $z$ be the antipode of $y$. The shorter $x,z$ arc has length $s\le d-1$. If it contains a mark, use its chord to complete the route on the opposite arc in $s+1$ steps. Otherwise the arc lies inside a gap of length $g\le d-1$. Choose the gap end $u$ nearer to the arc. The two unused parts of the gap have total length $g-s$, so the distance $r$ from $u$ to the arc satisfies $2r\le g-s$. Going from $x$ to $u$, across its chord and then to $y$ takes $s+2r+1$ steps. Thus the distance is at most $g+1\le d$.
	\end{proof}
	
	In the proof of Theorem~\ref{thm:large}, many gaps join the same two trees. We use a common estimate for their lengths. For an edge $e$ of a tree with specified terminals, its \emph{load} is the smaller of the two terminal counts in the components left by deleting $e$. Terminals are counted with multiplicity.
	
	\begin{lemma}\label{trees}
		Let $a_1,\ldots,a_N$ and $b_1,\ldots,b_N$ be terminals in two trees with positive integer edge lengths, where $N\ge2$. Repeated terminals are allowed. Suppose that the integers $l_1,\ldots,l_N$ satisfy
		\begin{equation}\label{regular}
			l_i+l_j+D(a_i,a_j)+D(b_i,b_j)\le2d+1\qquad(i\ne j),
		\end{equation}
		where $D$ denotes tree distance and $d$ is an integer. Then
		\begin{equation}\label{median}
			\sum_i l_i+\sum_e |e|\min\{2,\text{load of }e\}\le Nd+2,
		\end{equation}
		where the second sum is over the edges of both trees and $|e|$ is the length of $e$.
	\end{lemma}
	
	\begin{proof}
		In each tree choose a vertex minimizing the sum of the distances to the terminals, called a \emph{median}. Each component left by deleting the median is a \emph{branch}. Each branch contains at most $N/2$ terminals. Indeed, moving the median along the first edge into a branch with $b$ terminals changes the sum by $(N-2b)$ times the length of that edge. Thus the number of paths from terminals to the median through an edge equals its load.
		
		Group the indices by the branches of the first tree into rows and by those of the second into columns. A terminal at a median forms its own class in the corresponding partition. For each $i$, let $z_i$ be $l_i-d$ plus the distances from $a_i,b_i$ to their respective medians. For indices in different rows and different columns, both paths between corresponding terminals pass through the medians. By \eqref{regular}, $z_i+z_j\le1$. Since the $z_i$ are integers, all positive entries lie in a common row or column. Indeed, if two lie in different rows, they lie in the same column, and any positive entry outside this column would have to lie in both rows.
		
		Suppose first that the positive entries lie in a row $P$. We match $P$ to distinct indices outside $P$ in different columns. A subset of $P$ lying in a column $Q$ has $N-|P|-|Q|+|P\cap Q|\ge|P\cap Q|$ choices. A subset meeting two columns has the whole complement of $P$ as its neighborhood, of size at least $|P|$. Thus Hall's theorem~\cite{Hall} applies. Each matched pair has sum at most one, and every unmatched entry is nonpositive. Hence $\sum_i z_i\le |P|$. If $|P|>2$, the first edge of this branch has load $|P|$. Replacing its load by two saves at least $|P|-2$, since its length is at least one. As the total distance to the medians is the sum of the edge lengths times their loads, this proves \eqref{median}. The column case follows by symmetry. If there are no positive entries, summing $z_i\le0$ suffices.
	\end{proof}
	
	For fewer than $200$ chords we need a quantitative estimate for metric multigraphs. The \emph{rank} of a connected multigraph is its size minus its order plus one. A loop contributes two to the degree.
	
	\begin{lemma}\label{shapes}
		Let $m\ge6$ be even. Consider a connected metric multigraph of diameter at most $D$ with even degrees at least four, rank at most $m$, and total length $n$. Then $n\le mD$. Suppose $mD-n\le T=3m-7$ and $D>T$. Put
		\[
		b=\begin{cases}20T,&m=6,\\3T/(m-6),&m\ge8,\end{cases}
		\qquad B_0=T+mb.
		\]
		Choose a longest edge $AB$, possibly a loop, of length $D-\delta$, and a shortest path forest rooted at its distinct ends. Write $h(v)$ for the depth of $v$. For an edge $i$ outside this forest, called an omitted edge, let $l_i$ denote its length, $h_i$ the sum of its end depths and $\sigma_i=D-l_i-h_i$. Then $|\delta|\le b$ and there are $m$ or $m+1$ omitted edges.
		\begin{enumerate}
			\item If there are $m$, set $P'=\sum_v(\deg v-2)h(v)$.
			\item If there are $m+1$, there are two roots and two distinct omitted edges $e,f$ as follows, after possibly exchanging $A,B$. Both ends of $e$ belong to the tree of $A$. From one end $x$ a shortest path to $B$ avoids $e$, and $f=yw$ is its first omitted edge, traversed from $y$ to $w$. Let $a$ be the last common ancestor of $x,y$. Set $P'=\sum_v(\deg v-2)h(v)-2h(a)$. Then
			\[
			\sigma_e+\sigma_f+2h(a)\ge D-\delta+\dist(w,B)-h(w).
			\]
			Call $e,f$ reserved.
		\end{enumerate}
		In both cases $0\le P'\le B_0$ and $P'+\sigma_i\le B_0$ for every unreserved omitted edge $i$. In the second case $\dist(w,B)-h(w)\le B_0-P'$.
	\end{lemma}
	\begin{proof}
		Write $E=mD-n$, $P=\sum_v(\deg v-2)h(v)$ and let $N$ count the omitted edges. Then $N$ equals the rank plus the number of roots minus one. As each forest edge has length equal to the depth difference, subtracting the forest end depths from the full degree-weighted sum gives
		\begin{equation}\label{forest}
			P+\sum_i\sigma_i=(N-m)D+E .
		\end{equation}
		Here $\sigma_{AB}=\delta$, and the metric gap test against $AB$ gives $\sigma_i\ge-\delta$ for $i\ne AB$. At a nonroot, at most $\deg v-1$ omitted incidences can each receive $2h(v)/3$ from $P$. Thus
		\begin{equation}\label{pay}
			\sigma_i+\tfrac23h_i=\tfrac13\sigma_i+\tfrac23(D-l_i)\ge\delta/3
			\qquad(i\ne AB).
		\end{equation}
		For $N\le m$, the left side of \eqref{forest} is at least $(2-N)\delta$ for $\delta<0$, and at least $N\delta/3$ otherwise. Since $N\ge2$, this gives $E\ge0$, and if $E\le T<D$, then $N=m$ and $m|\delta|\le3T$.
		
		Suppose $N=m+1$. There are two roots. The cut between the trees has even size, so some omitted edge $e$ lies in the tree of $A$, after relabeling. Choose an end $x$ of $e$ minimizing $\dist(x,B)-h(x)$, preferring smaller depth in a tie. A shortest path to $B$ avoids $e$, since traversing it first would lower the difference or preserve it at a smaller depth. With $f,y,w,a$ as in the statement, the gap test for $e,AB$ and the route from $x$ via $f$ give
		\[
		\sigma_e+\delta\ge\dist(x,B)-h(x)
		=D-\sigma_f-2h(a)+\dist(w,B)-h(w).
		\]
		This proves the reservation inequality. If $\delta<0$, all $m-1$ unreserved terms except possibly $AB$ are at least $-\delta$, giving $E\ge(m-2)|\delta|$.
		
		For $\delta\ge0$ we can still pay \eqref{pay} from $P'$, with one possible exception. At a nonroot $a$, the parent incidence and the two directions to $e,f$ are unavailable to unreserved omitted edges. Indeed these directions lead to $x,y$, using $e,f$ themselves when the tree paths are empty. For $\deg a\ge6$, the remaining budget suffices since $\deg a-4\ge2(\deg a-3)/3$. Thus $E\ge(m-4)\delta/3$ unless $a$ is a nonroot of degree four with one remaining omitted incidence. In that case let $i$ be its edge. Since $f\ne AB$, keep $\sigma_{AB}=\delta$, use $\sigma_i\ge-\delta$, and apply \eqref{pay} to the other $m-3$ edges. This gives $E\ge(m-6)\delta/3$. In particular $E\ge0$ always.
		
		It remains to bound $\delta$ in this last case when $m=6$ and $E\le T$. Suppose $\delta>20T$, and let $L=D-\delta$. The reservation, the bounds on $AB,i$ and the three applications of \eqref{pay} sum to $D$. By \eqref{forest} their total slack, including any unused part of $P^{\prime}$, is at most $T$. Each of the three edges $g$ charged by \eqref{pay} has $l_g\ge L-3T/2$ and $h_g\ge2\delta-3T$, since $0\le\sigma_g+\delta\le3T$. Also $\sigma_i+\delta\le T$, and
		\[
		D-\delta\le \sigma_e+\sigma_f+2h(a)\le D-\delta+T,\qquad
		\dist(w,B)-h(w)\le T.
		\]
		Every nonroot other than $a$ at depth greater than $3T/2$ is a degree-four forest leaf with all three other incidences on the charged edges. Indeed, at degree four a missing charged incidence leaves $2h(v)/3>T$ unused. At degree at least six even $\deg v-1$ such incidences leave at least $(\deg v-4)h(v)/3>T$ unused. Call vertices at depth at most $3T/2$ shallow. Since $h_i\ge2\delta-T$ and the other end of $i$ is shallow, $h(a)\ge2\delta-5T/2$. Any proper descendant of $a$ would have depth greater than $3T/2$ and hence would be a leaf. But the parent incidence of $a$, the directions toward $e,f$, and $i$ use all four incidences. A child would therefore lie on the way to $x$ or $y$, making that leaf incident with $e$ or $f$, impossible. Thus $x=y=a$. The edge $e$ cannot be a loop since the parent, $f$ and $i$ also meet $a$. The other ends of the four edges at $a$ are shallow, and their lengths are at least $h(a)-3T/2$.
		
		Writing $z$ for the other end of $e$, the reservation bounds give
		$D+\delta-4T\le l_e+l_f\le D+\delta$.
		Hence $L\ge l_f\ge2\delta-4T$. Every omitted edge now exceeds $4T$, so $w$ lies in the tree of $B$ by the suffix bound. Also $l_i\ge l_f-5T/2$, since $l_e+h(z)\ge h(a)$ implies $l_f\le D+\delta-h(a)$.
		
		Match a charged edge $g=uv$ to $e$. Its matching costs at most $2D-l_e-l_g\le l_f+11T/2$. Reaching $a$ requires a final edge from a shallow vertex. Reaching $z$ costs at least the starting depth minus $3T/2$. Thus the cost is at least $h_g+h(a)-9T/2$, giving $L\ge l_f\ge2\delta+h(a)-13T$. In particular each charged edge exceeds $2\delta+3T/2$, since $h(a)>37T$. Matching $g$ to $AB$ costs at most $2\delta+3T/2$, too little to use a charged edge, $AB$, or two edges at $a$. Neither $u$ nor $v$ is $a$, since the parent edge of $a$ and $e,f,i$ account for all four incidences at $a$. Apart from $AB$ and the three charged edges, every edge joining the two trees is incident with $a$. A route from $u$ or $v$ to a root that crosses between the trees must therefore use an excluded edge or both enter and leave $a$. Thus the two matched routes stay in their respective trees, so $u$ and $v$ lie in opposite trees, say $v$ in that of $B$.
		
		In the matching to $e$, neither a charged edge nor $AB$ can be traversed, since its cost together with a final edge at $a$ exceeds $l_f+11T/2$. Therefore $v$ must reach $a$ via $f$ or $i$, even if its destination is $z$. The two routes together spend at least $h_g-3T$ reaching shallow vertices, in addition to the step along $f$ or $i$. The cost is at least $h_g-3T+l_f-5T/2>l_f+11T/2$, a contradiction.
		
		We have proved $|\delta|\le b$. In \eqref{forest} each unreserved $\sigma_i\ge-b$. With no reservation their sum plus $P'$ is $E$, and with a reservation it is at most $E+\delta-(\dist(w,B)-h(w))$. This gives all the stated bounds.
	\end{proof}
	
	\Needspace{6\baselineskip}
	\section{Proof of Theorem~\ref{thm:three} for diameter three}\label{sec:three}
	
	For $U\subseteq V(G)$, let $N_G(U)=\bigcup_{u\in U}N_G(u)$ and $N_G[U]=N_G(U)\cup U$. Denote by $e_G(U)$ the number of edges in $G[U]$ and by $e_G(U,V)$ the number of edges between disjoint sets $U,V$. We omit the graph subscript and braces for single vertices when there is no danger of confusion.
	
	\begin{proof}
		We first prove Lemma~\ref{lem:upper}. To the cycle $0,1,\ldots,n-1,0$ add the chords
		\[
		(0,6),\quad (0,10),\quad (3,8),\quad (5,11),\quad (3,n-2).
		\]
		For $12\le i\le n-3$, add $(3,i)$ if $i$ is even and $(0,i)$ otherwise. Since these chords are distinct, the graph has $n+5+(n-14)=2n-9$ edges.
		
		Let $A=N[0]$ and $B=N[3]$. They are disjoint and omit only $5,7,9,11$. Each of these four vertices has a neighbor in each of $A,B$, and all four lie on the $7$-cycle $5,6,\ldots,11,5$. Thus each is within three steps of every vertex. Pairs within $A$ or within $B$ are at distance at most two. Consequently, an endpoint of an edge between $A$ and $B$ is within three steps of the entire opposite set. By the edges $(1,2),(n-1,n-2)$ and those between consecutive indices from $12$ to $n-3$, only pairs in $\{0,6,10\}\times\{3,4,8,12\}$ remain.
		
		The paths $0,1,2,3$, $6,5,4,3$ and $10,11,12,3$ deal with pairs ending at $3$. The vertex $6$ reaches $4,8$ in two cycle steps and $10$ reaches $8,12$ in two. Since both $6$ and $10$ are adjacent to $0$, this also deals with the pairs starting at $0$. Finally, use $6,5,11,12$ and $10,11,5,4$. As $A\cap B=\varnothing$, the distance between $0$ and $3$ is three. Hence the diameter is three.
		
		The degrees of $0$ and $3$ are $\lfloor n/2\rfloor-3$ and $\lceil n/2\rceil-3$, respectively. Every other vertex has degree at most three and is adjacent to at most one of them. Thus at most $1+3+(\lceil n/2\rceil-4)+2+2=\lceil n/2\rceil+4<n$ vertices lie within two steps of any such vertex. It follows that the radius is also three.
		
		\medskip\noindent\emph{The lower bound.}
		Let $G$ have order $n$, diameter at most three and Hamilton cycle $C$. Let $H=G-E(C)$ and suppose $D=2n-e(G)=n-e(H)\ge10$. We shall prove that $G$ has radius three and $n\le2\,904$.
		
		Call a nonempty set $A$ \emph{distance-covering} if each vertex of $S=V(G)\setminus N[A]$ is within two steps of every vertex of $A$. For such a set let $g=|A|$, $B=N[A]\setminus A$, and let $U$ be the set of common neighbors of $A$. We first show that $g\ge3$ and, for $n>25$,
		\begin{equation}\label{dthree:cover}
			e_G(A)\le3g-11.
		\end{equation}
		This also excludes triples when $n>25$. For $A=V(G)$ the assertions follow from $n\ge3$ and $e(G)\le2n-10$.
		
		As $A$ is distance-covering, $B$ dominates $S$ and contains all ends of $C-A$. A vertex in $S$ with a unique neighbor in $B$ must reach all of $A$ through that neighbor, which therefore lies in $U$. Since a path between vertices of $S$ through $A$ has length at least four, both bounds of Lemma~\ref{dthree:path} apply to $G-A$ with forest $C-A$. Let $\delta=\sum_{b\in B}(|N(b)\cap A|-1)$. Of the $|B|+\delta+e_G(A)$ edges meeting $A$, exactly $2g-e_C(A)$ lie on $C$. Subtracting the remaining edges from $e(H)=n-D$, we obtain
		\begin{equation}\label{dthree:del}
			D-3g+e_G(A)+e_C(A)+\delta=|S|-e(H-A)\le\min\{6,3+|U|\}.
		\end{equation}
		For $g=1$ this implies $D\le9$, and for $g=2$ the same follows since $\delta=|U|$. Thus $g\ge3$. In particular, no vertex has eccentricity at most two, since it would form a distance-covering singleton.
		
		Suppose now that $n>25$ and $e_G(A)\ge3g-10$. Let $B_0$ consist of the vertices of $B$ with a unique neighbor in $A$, called their \emph{label}, and let $Z=B\setminus B_0$. For each vertex of $S$ with a chord to $B$ choose one such chord. Let $S_0$ consist of the vertices of $S$ with no such chord and let $E$ count the unchosen chords of $H-A$. Then $|S|-e(H-A)=|S_0|-E$.
		
		For $x\in S_0$ every path of length two to $A$ starts with a cycle edge, so the two cycle neighbors together must be adjacent to all of $A$. Thus their terms in $\delta$ sum to at least $g-2$, with a zero term outside $B$. Each term occurs at most twice. For $g\ge4$, \eqref{dthree:del} now yields
		\[
		\delta+e_C(A)+E\le |S_0|\le (g-2)|S_0|/2\le\delta .
		\]
		Equality forces $e_G(A)=3g-10$ and $e_C(A)=E=0$. Every positive term in $\delta$ occurs twice, so each vertex of $Z$ has both cycle neighbors in $S_0$.
		
		For $g=3$ let $Z_2=Z\setminus U$. Since each $x\in S_0$ has a cycle neighbor in $Z$, we have $|S_0|\le e_C(S_0,Z)\le2|Z|$. With $\delta=2|Z|-|Z_2|$, the two parts of \eqref{dthree:del} imply
		\[
		1+e_G(A)+e_C(A)+E+2|Z|-|S_0|
		\le |Z_2|\le |Z|\le2-e_G(A)-e_C(A).
		\]
		Thus $e_G(A)=0$ and $1\le |Z_2|\le2$. If $|Z_2|=1$, then $E=0$ and $|S_0|=2|Z|$. Otherwise $Z=Z_2$ and $3+E\le |S_0|\le4$. Here each $x\in S_0$ has both cycle neighbors in $B$, since $U$ is empty. Unless a chord lies in $B$ or in $S_0$, at most $E$ vertices of $S_0$ meet a chord. Choose three others. A short path between any two follows $C$, since a middle chord would lie in $B$. Their three arcs on $C$ each have length at least two, so any two together have length at least four. Hence each has length at most three, contrary to $n>25$. Thus $E=1$, the unchosen chord lies in $B$ or in $S_0$, and $|S_0|=4$.
		
		In either case for $g=3$, equality in $|S_0|\le e_C(S_0,Z)\le2|Z|$ shows that each member of $Z$ is flanked by $S_0$ and each $x\in S_0$ has exactly one cycle neighbor in $Z$. If the unique cycle neighbor of $x$ in $Z$ belongs to $Z_2$, then the other cycle neighbor of $x$ belongs to $B_0$.
		
		For all $g$, each $v\in S\setminus S_0$ has just its chosen chord, and neither cycle neighbor lies in $Z$. If its chord ends in $B_0$, then to reach all $g$ vertices in two steps we need $g=3$ and all three neighbors of $v$ in $B_0$, with distinct labels. Call such a vertex $v$ \emph{special}.
		
		For $i\in A$ let $Q_i=N_C(i)$. Since $e_C(A)=0$ and $Z$ is flanked by $S_0$, these are disjoint pairs in $B_0$ comprising all ends of $C-A$. For $p\in Q_i$ let $p^*$ be its cycle neighbor other than $i$. Thus $Q=\bigcup_i Q_i$ and $Q^*=\{p^*:p\in Q\}$ avoid $A\cup Z$.
		
		We show that all chords of $H-A$ meeting $B_0$ meet it in a single component of $C-A$. Only $g=3$ needs proof. If a chord lies in $B$, all four vertices of $S_0$ have degree two. Opposite pairs in their cyclic order have cycle distance at least four. Both pairs must use this chord as their middle edge, so its ends are flanked by disjoint pairs from $S_0$. If one end lies in $B_0$, its two cycle neighbors must be next to different members of $Z_2$, or $C$ would close after four steps. The other two vertices of $S_0$ are then also next to different members of $Z_2$. Their shared neighbor must lie in $B_0$, closing $C$ after eight steps. Thus any chord in $B$ lies in $Z_2$.
		
		Choose two degree-two vertices $x_1,x_2\in S_0$ next to $Z_2$ on $C$. For $|Z_2|=1$ or a chord in $B$, take the two cycle neighbors of a member of $Z_2$. Otherwise omit the ends of the chord in $S_0$. In this last case a short path between $x_1,x_2$ follows $C$ since there is no chord in $B$. In all cases they lie on an arc of length two or three with interior in $B$, in a component $R$ of $C-A$. Any chord in $S_0$ also joins vertices in one component. Indeed, if $x_1,x_2$ share a cycle neighbor in $Z_2$, the chord ends share the other. Otherwise extending the arc at both ends through $Z_2$ reaches the chord ends.
		
		For a special vertex $v$ with chord $vp$, a short path from either $x_i$ to $v$ avoids $A$. Its first step goes to $B$ and its last comes from $B_0$. Since no chord in $B$ meets $B_0$, it follows $C$ except possibly for the last step $pv$. The positions within three cycle steps of both $x_i$ lie on their short arc or one step beyond it at either end, hence in $S_0\cup B$. Thus at least one path uses $pv$, so $p$ lies in $R$ within two cycle steps of some $x_i$. If $p\in Q\cup Q^*$, the first two positions on one side of $p$ lie in $A\cup Q$, and at most one of the first two on the other side lies in $\{x_1,x_2\}$ since these vertices are nonadjacent on $C$. Thus one path follows $C$ to $v$. In particular, all such chords with $p\in Q\cup Q^*$ have both ends in $R$ on a common segment of length at most $3+3+3=9$.
		
		We return to arbitrary $g\ge3$. For a non-edge $ij$ of $G[A]$, let $p\in Q_i$ contribute to $ij$ if $p^*$ has label $j$. Suppose $p\in Q_i$ and $q\in Q_j$ do not contribute. A short path between them avoids $A$, since $ij,iq^*,jp^*$ are absent and any chord at $p$ or $q$ leads to a special vertex. If an end edge is a chord, its special vertex has no other chord. Otherwise the only possible chord is $p^*q^*$. Since $Q^*$ avoids $Z$, all chords used lie in $S_0$ or join special vertices to $Q\cup Q^*$. Each stays in one component of $C-A$, so $p,q$ are the ends of one component.
		
		Such pairs form a matching. Hence each non-edge needs at least two contributions, or one end on one side would be paired with both on the other. Each of the $2g$ ends contributes at most once. For $g=3$ there are three non-edges, and for $g\ge4$ there are $\binom g2-(3g-10)=g+(g-4)(g-5)/2$. Hence $g\le5$, every non-edge receives exactly two contributions and $Q^*\subseteq B_0$.
		
		Suppose the two members of $Q_i$ contribute to different non-edges. For each such $ij$, exactly one member of $Q_j$ contributes to $ij$, so $Q_j$ also splits its contributions. The two ends not contributing to $ij$ bound a component of $C-A$. The two non-edges at $i$ account for the two components next to $i$ on $C$. Hence both neighbors of $i$ in the cyclic order of $A$ split their contributions. Continuing around $C$, we obtain every component in this way. Since $Q^*\subseteq B_0$, the short paths between their ends use no chord in $S_0$. Each component therefore has at most four vertices, except possibly $R$ for $g=3$. If the short path in $R$ uses a chord, all its chord ends lie in a segment of length at most nine. The two ends of $R$ are reached from this segment by at most two more cycle edges in total. Thus $n\le5g$ for $g\ge4$ and $n\le3+2\cdot4+12$ for $g=3$, both impossible.
		
		Orient each non-edge from the label supplying both contributions. Every label has outdegree one. Choose a component of $C-A$ other than $R$ if $g=3$, and any component otherwise. On it take a maximal path in $C[B_0]$, which exists since the ends belong to $B_0$. Orient its edges according to their labels whenever these form a non-edge. Since the path has fewer edges than vertices, some vertex $v$ has no outgoing edge. Every member of $Q$ has an outgoing edge, so $v\notin Q$. As no chord of $H-A$ meets $v$, its only chord joins it to its label $i$.
		
		Let $i\to j$ and $p\in Q_j$. Since $p^*$ has the label to which $j$ points, different from $i$, a short path from $v$ to $p$ cannot start with $vi$. Nor can it end through $j$, since any cycle neighbor of $v$ adjacent to $j$ would belong to $B_0$ and supply an outgoing edge at $v$. Thus it avoids $A$. Since the first edge lies on $C$, any chord used would meet $p$ or $p^*$, forcing $g=3$ and both chord ends in $R$. But $v$ cannot reach $R$ along $C$ without passing through $A$. Therefore both members of $Q_j$ lie within three cycle steps of $v$. The only positions within three steps of both are $j$, its two cycle neighbors and their other cycle neighbors. None has label $i$. This proves \eqref{dthree:cover}.
		
		\medskip\noindent\emph{The ends of the chords.}
		Assume $n\ge2905$. We now choose a new set $B$ containing all isolated vertices of $H$ and the chord neighbor of each leaf outside $B$.
		
		Form $R$ from the isolated vertices of $H$, one end of each single-edge component and, in the other components, one leaf at each vertex with a leaf neighbor. The chord neighbors of the selected leaves form a set $P$ disjoint from $R$, since two adjacent leaves form a single-edge component. Take $B$ to consist of $P$ and the isolated vertices. The chosen leaves have distinct neighbors, so $|B|=|R|=r$, say. Since $e(H)\le n-10$, some vertex has chord degree at most one, so $r>0$.
		
		For $v\notin B$ let $h(v)=|N_H(v)\cap B|$ and
		$s(v)=\deg_H(v)-2+\min\{1,h(v)\}$. Since each leaf outside $B$ has $h(v)=1$, all terms $s(v)$ are nonnegative. Let $S$ be their sum and let $p$ count the positive terms. We will prove
		\begin{equation}\label{dthree:kern}
			r\le28,\qquad S\le22,\qquad r+S\le43,\qquad 3r+S\le89.
		\end{equation}
		Let $e=e_H(B)=e_H(P)$. In the degree sum outside $B$ each chord leaving $B$ is counted once and each chord outside $B$ twice. Adding the sum of $h(v)$ thus gives
		\[
		S+\sum_{v\notin B}\max\{h(v)-1,0\}=2(e(H)-e)-2(n-r)\le2r-20-2e.
		\]
		
		Mark $R\cup P$ on $C$ and let $W$ consist of the unmarked vertices. Let $c(v)=|N_C(v)\cap R|$ and $c_U=\sum_{v\in U}c(v)$, so $c_R+c_P+c_W=2r$.
		
		For each pair in $R$ choose a short path, preferring a nonessential path as in Lemma~\ref{dthree:path}. Removing end chords from a nonessential path leaves a nonempty cycle segment, since $R$ is independent in $H$ and its leaves have distinct chord neighbors. The ends of the segment determine the pair. Its length plus the number of ends in $P$ is at most three, as in Grigorescu~\cite[proof of Theorem~5]{G}. Consecutive marks account for at most $|R|+|P|\le2r$ pairs.
		
		If a segment skips a mark and both ends lie in $R$, its length is at most three, so at least one end is next to a mark on the segment. Charge the first step from that end, dividing equally if both ends qualify. A step can start only two such segments, of lengths two and three. If both occur, the first two positions after the start are marked, so both charges split. This costs at most $c_R+c_P$. A segment skipping a mark with one end in $P$ has length two and uses one cycle edge between $R$ and $P$. Each such edge lies in at most two such segments. The nonessential count is thus at most $2r+c_R+3c_P$.
		
		Each vertex has at most three neighbors in $R$, so middle chords in $P$ serve at most $9e$ pairs. A middle chord at $u\in R$ serves at most $2c(u)$ pairs. Indeed, the other end lies in $P$ and has no other chord neighbor in $R$, so both outer edges lie on $C$. A chord $uv$ in $W$ serves at most $c(u)c(v)\le c(u)+c(v)$ pairs and one from $v\in W$ to $P$ at most $3c(v)$. Hence the last two types serve at most
		\[
		\sum_{v\in W}c(v)(\deg_H(v)+2h(v))\le3c_W+2S+4(2r-20-2e-S),
		\]
		since $\deg_H(v)+2h(v)\le3+s(v)+2\max\{h(v)-1,0\}$ and $c(v)\le2$. Adding,
		\[
		\binom r2\le2r+3(c_R+c_P+c_W)+9e+2S+4(2r-20-2e-S)=16r-80+e-2S.
		\]
		As $2e\le2r-20-S$, multiplying by two and eliminating $e$ yields $5S\le35r-r^2-180$, negative for $r\ge29$. Completing squares yields $5(r+S)\le220-(r-20)^2$ and $5(3r+S)\le445-(r-25)^2$. Equality $r+S=44$ would require $r=20$ and $S=24$, contrary to $S\le2r-20$. Thus $r+S\le43$ and $S\le\min\{2r-20,43-r\}\le22$, proving \eqref{dthree:kern}.
		
		\medskip\noindent\emph{Intervals on the Hamilton cycle.}
		Let $Y$ consist of the vertices outside $B\cup N_C(B)$ with $s(v)=h(v)=0$, and let
		\[
		X=B\cup N_C(B)\cup Y\cup\{v\notin B:s(v)>0\}.
		\]
		For $v\notin X$, $s(v)=0$ and $h(v)\ge1$ imply $\deg_H(v)=h(v)=1$. We call such a vertex \emph{regular} and its chord neighbor in $B$ its \emph{label}.
		
		For $y\in Y$, all of $Y$ lies within distance three of $y$ in $G-B$, since no vertex of $Y$ has a neighbor in $B$. Here $y$ has degree four and every vertex $v$ has degree at most $4+s(v)$. Thus
		\[
		|Y|+p\le 1+4+12+36+S+3\sum_{v\in N(y)}s(v)\le53+4S.
		\]
		Indeed, the first four terms count $y$ and the first three distance levels for maximum degree four. A unit of $s(v)$ at distance one allows one extra vertex at distance two and three more at distance three. At distance two it allows one extra vertex at distance three. Vertices counted by $p$ within these levels are disjoint from $Y$, and each outside them uses one of its own units. The last bound holds also for $Y=\varnothing$.
		
		Call the $t$ components of $C[X]$ intervals. The set $X$ is a union of $r$ triples of consecutive vertices and at most $|Y|+p$ other vertices. By \eqref{dthree:kern},
		\[
		|X|\le3(r+S)+S+53\le204,\qquad t\le(r+S)+3S+53\le162.
		\]
		Since $n\ge2905$, the complement of $X$ on $C$ consists of $t$ nonempty paths, which we call gaps in this proof. Let $u$ count the gaps of $C-X$ containing at least two vertices.
		
		If $u>r+2S$, at least one such gap follows an interval contained in $Y$ whose last vertex $y$ satisfies $\sum_{v\in N(y)}s(v)\le2$. Indeed, at most $r+p$ intervals meet a triple or a positive term. For the others, both cycle neighbors of the last vertex have term zero. If the sum is at least three, the chord neighbors supply three units, at most three per chord. A vertex with $s(v)>0$ supplies at most $\min\{3,s(v)\}(2+s(v))\le6s(v)-3$. The total supply is at most $6S-3p$, so at most $2S-p$ further intervals fail. This excludes at most $r+2S$ intervals in all.
		
		For this $y$ the first two vertices of the gap have degree two in $G-B$ and count towards neither $|Y|$ nor $p$. A path that starts from $y$ in this direction can therefore contribute at most one vertex to the count, at distance three. In place of $1+3+9=13$ we may use one. Thus $|Y|+p\le53+S+6-12=47+S$, whence
		\[
		|X|\le 3r+S+47\le136,\qquad t\le r+S+47\le90.
		\]
		
		Identify two vertices $i,j\in B$ if they have at least two common neighbors when adjacent, or three otherwise. Keep the position of $j$ on $C$, delete the position of $i$ and join its two former cycle neighbors if needed. In the simple graph we lose one edge per common neighbor and also $ij$ if present. Since we add at most one edge, the size drops by at least two while the order drops by one. Thus $D$ cannot decrease. Distances cannot increase, since paths map to walks of at most the same length.
		
		Repeat until adjacent labels have at most one common neighbor and nonadjacent labels at most two. At most $r\le28$ vertices are lost. Thus the new order exceeds $25$, and the bounds for distance-covering sets still apply. Keep the notation $G,C,B$ for the resulting graph, cycle and label set. The numbers $n,|X|,t,u$ refer to the original graph. Since no regular vertex has a cycle neighbor in $B$, it retains its two cycle neighbors and its unique chord to the new $B$. The ends of each interval lie outside $B$ and survive, so the gaps do not change.
		
		Call a regular position $x$ of label $i$ with regular cycle neighbors \emph{bad} if some regular vertex $y$ satisfies $\dist_G(i,y)>2$ and neither cycle neighbor of $x$ has the label $j$ of $y$. Call $y$ a witness. Then $\dist_G(x,j)>2$ since $ij$ is absent. A short path from $x$ to $y$ cannot start or end with a chord. A middle chord would lead from a regular neighbor of $x$ to a label, whereas neither cycle neighbor of $y$ lies in $B$. Thus $\dist_C(x,y)\le3$.
		
		Cover each interval and the next two positions on either side. Since both cycle neighbors of each remaining member of $B$ lie in its interval, at least seven consecutive positions are covered around it. Start just after one such block of seven and go round $C$ once. At each uncovered bad position select it and cover it and the next six positions. The $w$ selections are at mutual cycle distance at least seven.
		
		For a family of positions, each uncovered or selected, draw $i\to j$ between distinct labels in the family if $ij$ is absent and every occurrence of $i$ in the family is next to label $j$. Each non-edge among these labels has an arrow. Indeed, if occurrences $x,y$ of nonadjacent labels $i,j$ both miss the other label at their neighbors, then $i$ cannot reach $y$ in two steps, and likewise for $j$ and $x$. Thus each is bad with the other as a witness. Both would have been selected, contrary to $\dist_C(x,y)\le3$.
		
		Take the $w$ selections and one uncovered occurrence per label on the uncovered paths. Choose a witness for each selection. Its label must occur next to every other occurrence of the selected label in the family. Otherwise that occurrence would also be bad, hence selected, and two selections sharing a witness would be at most six cycle steps apart. For each label the witness labels are therefore distinct and disjoint from its outneighbors. Suppose that a label occurs $b$ times in the family. If it has an unselected occurrence, choose that one. Otherwise choose any occurrence. All other $b-1$ occurrences are selected, so their distinct witness labels and all outneighbors must appear in the two positions next to the chosen occurrence. Thus $b$ plus the outdegree is at most three. Summing over $l$ labels with $m$ missing edges, we find that the family has at most $3l-m$ members and $m\le2l$.
		
		For any $l$ labels with $m$ missing edges and degrees $d_i$ among them, each adjacent pair has at most one common neighbor and every other pair at most two. Hence $\sum_i\binom{d_i}2\le2\binom l2-\frac12\sum_i d_i$. Using $(d_i-3)^2\ge0$, we obtain
		\[
		2l(l-1)\ge\sum_i d_i^2\ge6\sum_i d_i-9l=6l(l-1)-12m-9l .
		\]
		Thus $l(4l-13)\le12m$. For the preceding family $m\le2l$, so $l\le9$. Also twelve times the family size is at most $12(3l-m)\le l(49-4l)\le49^2/16<156$, so the family has at most twelve members.
		
		For $d\ge0$ let $A_d$ consist of the labels at positions of depth at least $d$ on the uncovered paths, where depth means the number of steps along the path to its nearer end. In particular, $w+|A_0|\le12$. If $K$ is a set of labels, call a position flanked by $K$ if its two neighbors have labels in $K$. Suppose $x$ has depth at least one and label $i\in K$, and $v\notin K$ is at distance three from $i$. If $x$ is flanked by $K\setminus N(v)$, then $v$ cannot be regular, since otherwise it would witness that $x$ is bad. A short path from $x$ to $v$ cannot start with the chord to $i$. A chord at the second step leads to a label distinct from $v$ and not adjacent to it. Since we extended the intervals by two positions and $x$ has depth at least one, the first three positions on either side of $x$ are regular. The path must therefore take two cycle steps to a vertex $y$ and then the chord from $y$ to its label $v$.
		
		Each $j\in K\setminus N(v)$ with an uncovered occurrence flanked by $K$ satisfies $\dist_G(j,y)\le2$. Otherwise that occurrence would be bad. Since $jv$ is absent and the neighbors of $y$ on $C$ are regular, $j$ must occur next to $y$. There are at most two such labels.
		
		Thus if each member of $K$ has a position of depth at least one flanked by $K$ and $|K|\ge3$, taking $v\notin N[K]$ shows that $K$ is distance-covering. This excludes triples. For a pair $K$ with both such positions at depth at least three, any failure of the distance condition produces $y$ at depth at least one. Both labels of $K$ must occur next to $y$. Thus each of the three labels in $K\cup\{v\}$ has an occurrence of depth at least one flanked by this triple, a contradiction. Since a distance-covering pair is also impossible, no such pair exists. Five consecutive positions on an uncovered path cannot have the same label. Applying the argument to the middle position with $K=\{i\}$ forces any vertex at distance three from $i$ to equal $i$, contrary to the exclusion of eccentricity two or less.
		
		Fix $d\ge1$. Form the arrows using all positions of depth at least $d$, and then restrict them to $A_{d+1}$. A label sending two arrows has no third nonneighbor there, since such a label would point to it and force a third neighbor at some position of depth at least $d$. No directed cycle of length $h\ge3$ occurs. Starting at a cycle label of depth at least $d+1$, its successor occurs at depth at least $d$ flanked by its predecessor and successor. Repeating this argument with each label as the starting point, we find that the cycle labels form a distance-covering set. Each has an occurrence flanked by its predecessor and successor, so no arrow joins nonconsecutive cycle labels. They therefore span $\binom h2-h$ edges. This exceeds $3h-11$ by $1+(h-4)(h-5)/2$, contrary to \eqref{dthree:cover}.
		
		In the complement $R$ of $G[A_{d+1}]$ choose one arrow per edge. Let $F$ consist of the labels sending two chosen arrows and $T$ the rest. Each member of $F$ has degree two in $R$ and receives no chosen arrow. Thus $F$ is a clique in $G$ of order at most three by the common neighbor bound. For $l=|A_{d+1}|\ge3$ the set $T$ is nonempty and $R[T]$ is a forest, since any cycle with outdegrees at most one would be directed. Counting the $2|F|$ edges from $F$ to $T$ in $R$ and at most $|T|-1$ edges in $R[T]$, we obtain
		\[
		l(4l-13)\le12e(R)\le12(2l-|T|-1)\le12(l+2).
		\]
		Thus $l\le7$. If $l=7$, then $105\le12(13-|T|)$, so $|T|\le4$ and $|F|=3$. Each member then has two neighbors in $T$ in $G$. These pairs must be disjoint, since two members of $F$ already share the third. This contradicts $|T|=4$. Hence $|A_2|\le6$.
		
		Suppose $A_d=A_{d+2}=A$ has order $l\ge4$. Use the preceding orientation with $d+1$ in place of $d$. Each label occurs at depth at least $d+1$ flanked by $A$, so $A$ is distance-covering. Thus \eqref{dthree:cover} yields
		\[
		\binom l2-3l+11\le e(R)\le 2l-|T|-1,\qquad |T|\le 5l-12-\binom l2\le3.
		\]
		Hence $F$ is nonempty and $|T|\ge2$, since each member of $F$ points to two vertices in $T$. For $|T|=3$ equality holds and $R[T]$ is a tree.
		
		Use all arrows on $A$ again. Suppose $K\subseteq A$ dominates $A\setminus K$, no arrow goes from $K$ to $A\setminus K$, and each $v\notin N[K]$ has at most one neighbor in $A$. We claim that $K$ is distance-covering. If $i\in K$ has distance three from such a vertex $v$, then $v\notin A$ by domination. Since $A$ is distance-covering, $v$ has a unique neighbor $j\in A\setminus K$. Since $i$ does not point to $j$, some occurrence at depth at least $d+1$ is flanked by $A\setminus\{j\}$. Applying the preceding argument with the full set $A$ in place of $K$ forces all $l-1\ge3$ labels of $A\setminus\{j\}$ to occur at the two neighbors of $y$. Hence $K$ is distance-covering.
		
		If at most one member $a$ of $F$ receives an arrow from $T$, take $K=T\cup\{a\}$, choosing any $a\in F$ if necessary. Since $F$ is a clique and two omitted vertices already share $a$ as a common neighbor, the three conditions hold. For $|T|=2$ this contradicts the exclusion of triples. For $|T|=3$ there is one edge of $G$ in $T$ and one from $a$ to $T$, contrary to \eqref{dthree:cover} for four vertices.
		
		Hence two distinct members of $F$ receive arrows from $T$. If $|T|=2$, each member of $T$ has at least three nonneighbors in $A$. Indeed it misses all of $F$, and for $l=4$ the bound $e(R)\ge5$ forces the edge in $R[T]$. Each member of $T$ can therefore send at most one arrow. Since every member of $F$ points to both, we obtain a directed $4$-cycle.
		
		Let $|T|=3$ and consider an arrow $u\to a$ from $T$ to $F$. If this is the only outgoing arrow of $u$, then in the chosen orientation $a\to u$ and $u$ is the unique sink of the tree $R[T]$. Indeed, its $|T|-1$ edges have distinct tails. The other target of $a$ has a directed path to $u$, forming a directed cycle of length at least three. Thus $u$ sends two arrows and has degree two in $R$. It is a leaf of $R[T]$ and $a$ is its only neighbor in $F$ in the graph $R$.
		
		Consequently the two leaves point back to different members of $F$. Every member of $F$ points to at least one leaf, so $|F|=2$ and both point to the middle vertex. Thus $G[A]$ consists of a $4$-cycle and an isolated vertex. The latter sends at most one arrow. Omit two opposite cycle vertices to which it sends none. The remaining triple dominates the omitted vertices and sends no arrow to them. The two omitted vertices are nonadjacent and already have two common neighbors in $A$. By the identification step they have no other common neighbor. Thus the triple is distance-covering. This contradicts \eqref{dthree:cover}. Hence $A_d\ne A_{d+2}$ whenever $d\ge1$ and $|A_d|\ge4$.
		
		Let $L$ be the maximum order of an uncovered path, or zero if none remains. For $d\ge1$ and $|A_d|\ge4$ we proved a decrease within two steps. For $|A_d|=3$ equality $A_d=A_{d+1}$ would place all three labels at depth at least one flanked by the triple. For $|A_d|=2$ and $d\ge2$ equality is likewise impossible by the pair argument at depth at least three. Thus $|A_2|\le6$ implies $|A_8|\le3$, $|A_9|\le2$ and $|A_{10}|\le1$. If $L\ge25$, a position of depth twelve and the two positions on each side would all have depth at least ten and hence the same label. Thus $L\le24$. If $|A_2|\le3$, then $|A_4|\le1$ and the same argument at depth six yields $L\le12$. Otherwise $w\le8$ since $w+|A_0|\le12$. Thus $(L+7)w\le\max\{19\cdot12,31\cdot8\}=248$.
		
		The $t-u$ one-vertex gaps contribute one vertex each. In the other $u$ gaps the extensions cover at most $4u$ vertices. Each selection covers at most seven further vertices and can increase the number of uncovered paths by at most one. There are therefore at most $u+w$ such paths. Restoring the original intervals, we obtain
		\[
		\begin{aligned}
			n&\le |X|+(t-u)+4u+7w+L(u+w)\\
			&=|X|+t+(L+3)u+(L+7)w\le |X|+t+27u+248.
		\end{aligned}
		\]
		By \eqref{dthree:kern}, $r+2S\le43+22=65$. If $u\le r+2S$, then $n\le204+162+27\cdot65+248=2\,369$. Otherwise $u\le t\le90$, so $n\le136+28\cdot90+248=2\,904$. Both bounds contradict $n\ge2905$. Together with the construction, this proves Theorem~\ref{thm:three}.
	\end{proof}
	
	\section{Proofs of Theorems~\ref{thm:large} and~\ref{thm:construct}}\label{sec:large}
	
	\subsection{Extremal constructions}\label{sec:combine}
	
	We first show that, whenever $1\le d\le\lfloor n/2\rfloor$,
	\begin{equation}\label{inverse}
		f(d,n)-n=\min\{k\ge0:n\le M_k(d)\}.
	\end{equation}
	One inequality follows by counting the chords in a graph attaining $f(d,n)$. Conversely, if $n\le M_k(d)$, contract cycle edges to reach order $n$, deleting loops and duplicates. This preserves a Hamilton cycle and increases neither the diameter nor the number of chords. Now slide one end of each chord along the cycle, one step at a time, until it becomes a cycle edge, allowing repeated edges. A shortest path uses the moved chord at most once, and can replace it by the new chord and one cycle edge. Thus the diameter increases by at most one per step. Since it starts at most $d$ and ends at $\lfloor n/2\rfloor$, some step has diameter $d$. Removing duplicate edges at this step does not change distances.
	
	For the rest of the proof let $d\ge4$. By~\cite[Lemmas~1 and~2]{Wang} and Lemma~\ref{odd},
	\[
	M_0(d)=M_1(d)=2d+1,\qquad M_2(d)=4d-2,\qquad M_3(d)=4d .
	\]
	These values and \eqref{inverse} prove the first three cases of Theorem~\ref{thm:large} for every admissible $n$. For $n>4d$ we need at least four chords.
	
	We shall prove that whenever $k,d\ge4$ and $M_k(d)\ge5000000$,
	\begin{equation}\label{finite}
		M_k(d)=
		\begin{cases}
			\max\{(d-1)k+d+1,(d-2)k+2d+2\}, & d,k\text{ even},\\
			(d-1)k+d+1, & d\text{ even},\ k\text{ odd},\\
			(d-2)k+2d+2, & d\text{ odd},\ k\text{ even},\\
			(d-2)k+d+6, & d,k\text{ odd}.
		\end{cases}
	\end{equation}
	
	For $n>4d$, we find the least integer $k\ge4$ for which the right-hand side of \eqref{finite} is at least $n$. For even $d$ this requires either $(d-1)k+d+1\ge n$, or $k$ even and $(d-2)k+2d+2\ge n$. For odd $d\ge5$ the same alternatives apply with the first inequality replaced by $(d-2)k+d+6\ge n$, since $d+6<2d+2$. Solving the first inequality over all integers and the second over even integers gives the two candidates in Theorem~\ref{thm:large}. Both candidates are at least four since $n\ge4d+1$. For either parity the even candidate gives
	$k\le2\lceil(n-2d-2)/(2d-4)\rceil\le(n-2d-2)/(d-2)+2\le n-2d$.
	
	\Needspace{6\baselineskip}
	\begin{proof}[Proof of Theorem~\ref{thm:construct}]
		We first realize each order on the right-hand side of \eqref{finite} by a graph of diameter at most $d$. We then shorten some gaps to obtain order $n$ while keeping the diameter equal to $d$. Figure~\ref{fig:constructions} shows the three choices of chords. The first two order bounds are due to Wu and Xu~\cite[Lemmas~2.3 and~2.4]{WX}. When $d,k$ are both odd, their Lemma~2.3 yields $(d-2)k+d+5$. The third construction increases this order by one.
		
		\medskip\noindent\emph{One center.}
		For even $d=2r$ and $k\ge4$, choose $k+1$ marks $a,v_1,\ldots,v_k$ in this order on a cycle and add the $k$ chords $av_i$. The two gaps at $a$ have length $d$ and the other gaps have length $d-1$. The order is $2d+(k-1)(d-1)=(d-1)k+d+1$. A vertex $j$ steps from $a$ along a gap at $a$ can reach $a$ in at most $\min\{j,d-j+1\}\le r$ steps. On any other gap a vertex reaches the nearer end in at most $r-1$ steps and then uses one chord to reach $a$. Thus the diameter is at most $2r=d$.
		
		\begin{figure}[htbp]
			\centering
			\definecolor{redmark}{HTML}{AD392F}
			\definecolor{bluemark}{HTML}{1B597E}
			\definecolor{arcink}{HTML}{26343E}
			\begin{tikzpicture}[
				line cap=round, line join=round, font=\small,
				redend/.style={circle,draw=white,line width=.45pt,fill=redmark,inner sep=0pt,minimum size=5.3pt},
				blueend/.style={rectangle,draw=white,line width=.45pt,fill=bluemark,inner sep=0pt,minimum size=5.1pt},
				arcval/.style={font=\footnotesize,inner sep=.3pt},
				bridge/.style={preaction={draw=white,line width=2.8pt},line width=.8pt}
				]
				\foreach \panel/\offset in {1/0,2/5.29,3/10.58}{
					\begin{scope}[xshift=\offset cm]
						\foreach \i in {0,...,7}
						\coordinate (w\i) at ({135-45*\i}:1.67);
						\draw[arcink,line width=.75pt] (0,0) circle (1.67);
						\draw[arcink,line width=1.65pt] (w0) arc (135:45:1.67);
						\ifnum\panel=1
						\foreach \i in {0,2,3,4,5,6,7}
						\draw[redmark,line width=.78pt] (w1)--(w\i);
						\foreach \i in {0,...,7} \node[redend] at (w\i) {};
						\node[above=1pt] at (w1) {$a$};
						\foreach \i in {2,...,7}
						\node[arcval] at ({112.5-45*\i}:2.10) {$d-1$};
						\node at (0,-2.52) {(a) One center, $k=7$};
						\else
						\foreach \i in {2,4,6} \draw[redmark,line width=.85pt] (w0)--(w\i);
						\foreach \i in {3,5,7} \draw[bridge,bluemark] (w1)--(w\i);
						\ifnum\panel=3
						\draw[bridge,arcink,dashed,line width=1.05pt] (w2)--(w4);
						\node[below right=0pt] at (w4) {$v$};
						\node at (0,-2.52) {(c) Extra chord $uv$, $k=7$};
						\else
						\node at (0,-2.52) {(b) Two centers, $k=6$};
						\fi
						\foreach \i in {0,2,4,6} \node[redend] at (w\i) {};
						\foreach \i in {1,3,5,7} \node[blueend] at (w\i) {};
						\node[above left=0pt] at (w0) {$a$};
						\node[above=1pt] at (w1) {$b$};
						\node[above right=0pt] at (w2) {$u$};
						\foreach \i in {2,...,7}{
							\pgfmathtruncatemacro{\loss}{(\i==2 || \i==7 || (\panel==3 && (\i==3 || \i==4))) ? 1 : 2}
							\node[arcval] at ({112.5-45*\i}:2.10) {$d-\loss$};
						}
						\fi
						\foreach \i in {0,1}
						\node[arcval] at ({112.5-45*\i}:1.96) {$d$};
					\end{scope}
				}
			\end{tikzpicture}
			\caption{The constructions in Theorem~\ref{thm:construct}. The arcs show the initial gap lengths. The two thick arcs retain length $d$. In (b) and (c), circles and squares distinguish the two colors. The dashed chord in (c) joins two leaves of the same star.}
			\label{fig:constructions}
		\end{figure}
		
		\medskip\noindent\emph{Two centers.}
		For even $k\ge2$ choose $k+2$ marks on a cycle. For odd $d,k\ge5$ choose $k+1$ marks. Color the marks alternately red and blue. Let $a,b,u$ be consecutive marks, with $b$ blue. Join $a$ to every other red mark and $b$ to every other blue mark. For odd $k$ there are at least three red marks. In this case choose a red mark $v$ distinct from $a,u$ and add the chord $uv$. Each star has $k/2$ edges for even $k$ and $(k-1)/2$ for odd $k$. Hence the total number of chords is $k$ in either case.
		
		Choose the length of each gap to be $d$ minus the number of its ends outside $\{a,b\}$. Increase the lengths of the two gaps at $u$ by one each. For odd $k$ do the same at $v$. In that case all four gaps are distinct since $u,v$ are red. As every mark outside $\{a,b\}$ occurs at two gap ends, the order is
		\[
		\begin{cases}
			(k+2)d-2k+2=(d-2)k+2d+2,& k\text{ even},\\
			(k+1)d-2(k-1)+4=(d-2)k+d+6,& k\text{ odd}.
		\end{cases}
		\]
		Each gap has length at most $d$. For vertices in different gaps consider two routes, one through the red ends of the gaps and the other through the blue ends. For each color the distance between its two ends is at most the number of those ends outside $\{a,b\}$, by way of the center of that color. Since the portions of the routes along the gaps have total length equal to the sum of the two gap lengths, the two routes together have length at most $2d$ plus the number of enlarged gaps in the pair. If both gaps were enlarged, their red ends coincide or are joined by $uv$. This saves at least one step, so in every case the sum is at most $2d+1$. One route therefore has length at most $d$.
		
		\medskip\noindent\emph{The prescribed order.}
		For $n>4d$ take $k$ as in Theorem~\ref{thm:construct}. If $d$ is even and $n\le(d-1)k+d+1$, use one center. Otherwise use two centers, adding $uv$ when $k$ is odd. By the calculation preceding the proof, the chosen construction has order at least $n$. For $2d+2\le n\le4d-2$ take the two-center construction with $k=2$. Its order is $4d-2$ and its chords form a matching.
		
		In the first construction keep the two gaps at $a$ unchanged. In the other two keep the gaps from $a$ to $b$ and from $b$ to $u$. In each case these two gaps have length $d$. Shorten the other gaps one edge at a time, keeping each length positive. There are at most $k$ such gaps. Since $2d+k\le n$, we can stop at order $n$. No chord becomes a cycle edge. In the first construction the two gaps at the center are unchanged, and in the other two every chord joins marks of the same color while consecutive marks have different colors. Shortening a gap contracts cycle edges and cannot increase the diameter.
		
		For the reverse bound take the two vertices at distance $\lceil d/2\rceil$ along the fixed gaps from their common end. A path between them must leave each gap through an end. Using the common end twice, one common and one outer end, or both distinct outer ends costs at least $2\lceil d/2\rceil$, $d$, or $2\lfloor d/2\rfloor+1$, respectively. Thus the diameter is $d$.
		
		For $n=2d,2d+1$ take $C_n$. For $n=4d,4d-1$ use the three disjoint chords in Lemma~\ref{odd}, shortening the gap from $0$ to $2$ by one if $n=4d-1$. Contraction preserves these chords and the diameter is at most $d$. Since $d-1\ge3$, Lemma~\ref{odd} also yields $M_3(d-1)=4(d-1)<n$, proving equality.
		
		The centers meet every chord except possibly $uv$. For a matching of size at most three, two vertices also meet all but at most one chord. Optimality for $n\le4d$ follows from \eqref{inverse} and the values of $M_j(d)$ for $0\le j\le3$. For $n>4d$ we defer the assertion of optimality to the end of the proof of Theorem~\ref{thm:large}.
	\end{proof}
	
	Before shortening, the constructions give the lower bounds in \eqref{finite} for all $k,d\ge4$. For the upper bounds fix $k\ge4$ and suppose that a graph $G$ obtained by adding at most $k$ chords to a cycle $C$ of order $n\ge5000000$ has diameter at most $d$ and that $n$ exceeds the applicable expression in \eqref{finite}. We may assume that $G$ has exactly $k$ chords, since $n>(d-2)k$ leaves enough nonedges to add any missing chords.
	
	Let $m$ be the least even integer greater than $k$. Apply Lemma~\ref{odd} with $j=m-1$ to get
	\begin{equation}\label{scale}
		5000000\le n\le md,\qquad m\le k+2.
	\end{equation}
	For $k\ge2\,000$ we use \eqref{scale} to select equally spaced marks. For $4\le k<2\,000$ it gives $d\ge2\,500$, and for $k<200$ it gives the stronger estimate needed in Section~\ref{sec:metric}.
	
	\Needspace{9\baselineskip}
	\subsection{At least \texorpdfstring{$2\,000$}{2000} chords}\label{sec:many}
	Put $r=\lfloor d/2\rfloor$ and $q=2r-1$. By the assumed violation of \eqref{finite}, $n>qk+d$, so $n>15d$.
	
	We shall select marks, each incident with just one chord whose other end is unselected. Call that end the \emph{label} of the selected mark. Let $S$ count the selected marks, $B_1$ the successive pairs in their cyclic list not joined by a gap of length $q$, and $H$ the chords joining labels. Call a gap \emph{central} if it is the middle gap of four consecutive selected marks with all three gaps of length $q$, and the next gap outside each end of this run has length at least three. Here and below, consecutive marks in a run are consecutive among all marks.
	
	\medskip\noindent\emph{Selection for $4\le d\le25$.}
	Here $k\ge n/25-2$ by \eqref{scale}. We choose $c$ roots whose balls of radius $r$ cover all but $U$ vertices, with
	\begin{equation}\label{covercost}
		103c+7U<k-400.
	\end{equation}
	If some ball of radius $r$ about $x$ contains at most $k/104$ chord incidences, take $x$ and all neighbors of this ball outside it as roots. Indeed, a connected set of $s$ vertices with $t$ chord incidences sends at most $2s+t-2(s-1)=t+2$ edges to its complement. A shortest path from $x$ to a vertex outside the ball reaches an outside root after $r+1$ steps, leaving at most $r$ steps. Thus $U=0$ and $c\le k/104+3$, which gives \eqref{covercost} since $k\ge199\,998$.
	
	Otherwise, among the balls of radius $r$ centered at the vertices still uncovered, some chord end belongs to more than a fraction $1/208$ of them, by averaging over the $2k$ chord incidences. Choose it as the next root. Stop when all vertices are covered or when $1\,500$ roots have been chosen. Then
	\[
	U\le n(1-1/208)^{1500}\le n\exp(-1500/208)<n/1300.
	\]
	Now $103c+7U\le154\,500+7n/1300<n/25-402$, proving \eqref{covercost}.
	
	Take a breadth-first forest from the roots on the covered vertices and delete its chords. Each remaining path has a unique vertex without a parent on that path. Depths increase in both directions from it. A path containing a root therefore has order at most $2r+1=q+2$. In every other path the vertex of least depth is a chord child, giving order at most $q$, or at most $q-2$ if the child has depth at least two. The total deficit, allowing $q+2$ per root and $q$ per chord, including unused chords, is $D=(q+2)c+qk-(n-U)<(q+2)c+U$.
	
	Select the middle mark of each nonroot path of order $q$ that meets no chord besides its incoming chord. Its label is a root. We have
	\[
	S\ge k-D+(q-1)H,\qquad B_1\le c+D-qH+U .
	\]
	Indeed, each deficient nonroot path costs at least one unit. If a forest chord from a full nonroot path spoils that path, its child's path has deficit at least two, paying also for the spoiled path. Each unused chord pays for its own absence and at most two spoiled paths, since $q\ge3$. Each of the $H$ chords joining labels is unused and spoils no nonroot path, so it costs only one absence and leaves $q-1$ units to spare. Thus at most $c+D-qH$ paths remain unselected. Consecutive selected paths with no uncovered vertex between them give a gap of length $q$, proving the second inequality.
	
	For $r\ge3$, each selected mark has at least $r-1$ unmarked vertices on either side. Thus a run of four selected marks with successive gaps of length $q$ gives a central gap. When $r=2$ we use a run of seven, for which both gaps at the middle mark are central. Put $b=3$ for $r\ge3$ and $b=6$ for $r=2$. The number of these runs is at least
	\[
	\begin{aligned}
		S-bB_1
		&\ge k-(b+1)D-b(c+U)+\bigl((b+1)q-1\bigr)H\\
		&> k-\bigl((b+1)(q+2)+b\bigr)c-(2b+1)U+\bigl((b+1)q-1\bigr)H .
	\end{aligned}
	\]
	For $r\ge3$ this exceeds $400+18H$ by \eqref{covercost}, since $5\le q\le23$. For $r=2$ it exceeds $k-41c-13U+20H>400+18H$, since either $U=0$ or $c\le1\,500$, $U<n/1300$ and $k\ge n/5-2$.
	
	If $d=5$ and some vertex has eccentricity at most three, the first case for odd $d$ below applies directly. For $d=5$ with no such vertex, the middle three marks of a run of seven cannot all have the same label $a$. Indeed, the vertices within one cycle step of these marks have distance at most two from $a$. Every other vertex $z$ is at cycle distance at least five from the middle mark. Take the vertex one step from that mark away from a shortest cycle arc to $z$. Its cycle distance to $z$ is at least six, and a path of length at most five to $z$ must take its first chord at one of the middle three marks. It therefore reaches $a$ after at least two steps, giving $\dist(a,z)\le3$. Thus when $d=5$ and no vertex has eccentricity at most three, we can choose a central gap with distinct labels from each run. Each gap can be chosen by at most two runs. In all cases still under consideration we have more than $190+9H$ central gaps, with distinct labels at their ends when $d=5$.
	
	\medskip\noindent\emph{Selection for $d\ge26$.}
	For $26\le d\le27$, \eqref{scale} gives $k\ge n/27-2>6\,200$. For $d\ge28$ we use $k\ge2\,000$. Section~\ref{sec:metric} will also use the forest estimates when there are fewer chords and the diameter is large. We prove the estimates in each of the following ranges.
	\[
	(d\ge26,\ k\ge6\,200),\qquad (d\ge28,\ k\ge2\,000),
	\qquad (d\ge2\,500,\ k\ge200).
	\]
	The final selection will use only the first two hypotheses.
	
	Let $AB$ be a longest gap, of length $d-\delta$. In the weighted graph of marks take a shortest path forest $F$ from $A,B$, with depths $h$. We will also use the following count with every vertex of $C$ treated as a mark. Outside $F$ there are $u$ chords and $k+2-u$ gaps, called unused chords and omitted gaps, since $F$ has two trees. For each omitted gap $i=xy$ of length $l_i=d-\delta_i$, let $h_i=h(x)+h(y)$ and $w_i=Q-l_i-h_i$, where $Q$ is a parameter. Then
	\begin{equation}\label{manyforest}
		(Q-2)k+2Q-n=(Q-2)u+\sum_i w_i+2\sum_v(h(v)-1),
	\end{equation}
	where $v$ ranges over children on forest chords. Indeed, the sum of the end depths over all gaps is twice the sum of all depths. A forest gap of length $l$ with child $x$ accounts for $2h(x)-l$. Subtracting these terms yields $\sum_i(l_i+h_i)=n+2\sum_v h(v)$, as required.
	
	We use the choice of an endpoint in Lemma~\ref{shapes} twice below. Suppose $u=0$ and an omitted gap $e$ lies in the tree of $A$. Among its ends choose $z$ minimizing $\dist(z,B)-h(z)$, preferring smaller depth in a tie. As before, a shortest path from $z$ to $B$ avoids $e$. Let $f=xy$ be its first omitted gap and $a$ the last common ancestor of $z,x$. The tree path from $z$ to $x$ has length $h(z)+h(x)-2h(a)$, and $\dist(y,B)\ge h(y)$. Hence
	\begin{equation}\label{firstomitted}
		\dist(z,B)-h(z)\ge Q-w_f-2h(a).
	\end{equation}
	If $a\ne A$, either this tree path contains a chord with child depth at least $h(a)+1$, or the parent edge of $a$ is a chord. Indeed, in the absence of a chord the path extended by $e,f$ uses both cycle edges at $a$, even if $z=x$.
	
	If $u=0$ and all omitted gaps cross between the trees, call this the crossing case. Then $k+2$ is even by the cut parity of $C$. Take $Q=d$ in this case, so the left side of \eqref{manyforest} is less than $-2$ by our assumption on $n$. Otherwise take $Q=q+2$, so the left side is at most $d$. In the latter case reserve the term $Q-2$ of one unused chord if $u>0$. If $u=0$, take $e,z,f,a$ as above, interchanging the roots if needed. By the choice of $z$ and \eqref{pair},
	\[
	\dist(z,B)-h(z)\le 2d+2-l_e-l_{AB}-h_e\le w_e+\delta+2.
	\]
	Thus $w_e+w_f+2h(a)\ge Q-\delta-2$ by \eqref{firstomitted}. Reserve the terms of $e,f$ and, if $a\ne A$, of the forest chord indicated above. They total at least $d-\delta-4$.
	
	Since $d-\delta\ge n/(2k)>q/2$, we have $\delta<d/2+1$. Maximizing the distance from any mark $x$ to the gap $AB$ as in Lemma~\ref{gaptest} yields $2h(x)\le\dist(x,A)+\dist(x,B)\le d+\delta+1$. For $i\ne AB$ both matchings with $AB$ cost at least $h_i$, so
	\begin{equation}\label{distbound}
		h_i\le\delta_i+\delta+2.
	\end{equation}
	At each nonroot end of an omitted gap assign its incidence to the parent chord, or failing that to a child chord, or finally to an unused chord. There is always a choice since each mark meets a chord. A forest chord receives at most two assignments at its child and one at its parent, since in the latter case the parent has a parent gap. An unused chord receives at most one per end, for the same reason.
	When reserving a chord on the $z,x$ path choose one with deepest child. At this child at least one cycle direction leads along the path or along $e$ or $f$. Thus at most two unreserved gaps are assigned to the reserved chord, including a possible assignment at its parent. This also holds for a reserved unused chord, and for the parent chord of $a$ when both cycle directions at $a$ are occupied.
	
	We first prove $|\delta|\le5$. If $\delta\le-6$, then each omitted gap other than $AB$ has $w_i\ge|\delta|-2$. Apart from the reserved terms and $AB$, there are at least $k-2$ terms of this size, counting unused chords as well, since $|\delta|\le d$. This is impossible since the difference between the left side of \eqref{manyforest} and the reserved sum is at most two and $w_{AB}\ge-|\delta|$.
	
	Let $t=\delta\ge5$. Exclude $AB$, the reserved gaps and the gaps assigned to a reserved chord. Apart from the reservation these exclusions cost at most $2(t+2)$, since $w_{AB}\ge0$. For each remaining gap transfer to each end of depth $p$ from the assigned forest chord the amount
	\[
	\tau(p)=\begin{cases}0,&p\le1,\\ 2p/3-1/2,&p\ge2.\end{cases}
	\]
	Indeed $2\tau(p)+\tau(p-1)\le2(p-1)$ for a forest chord with child depth $p\ge1$. If both ends use only forest chords or are roots and $h_i\ge3$, the contribution is at least
	\[
	Q-d+\delta_i-h_i/3-7/6\ge Q-d+(2t-11)/6.
	\]
	Here at least one end has depth at least two. For $t\ge6$ the bound is at least $t/36$, as is the contribution when $h_i\le2$. This also holds for $t=5$ unless $d$ is even in the crossing case. Indeed $Q=d+1$ suffices, and for odd $d$ equality in \eqref{distbound} would require both matching costs to equal $h_i$, with the rounding term one. But then the parity in \eqref{pair} is that of $l_i+h_i=d+7$, which is even. Thus the depth bound improves by one.
	
	At an end of positive depth $p$ assigned to an unused chord transfer $(p-1)/2$. Since $\tau(p)\ge(p-1)/2$, a gap using an unused chord contributes at least $w_i+(h_i-2)/2\ge-2$. After at most two such losses each unreserved unused chord retains at least
	\[
	d-2-(d+t-1)/2-4\ge d/4-6.
	\]
	Of the $k+2-u$ omitted gaps, at most five were excluded and at most $2u$ use an unused chord. The left side of \eqref{manyforest} minus the reserved sum is at most $t+4$. Allowing $2(t+2)$ for the exclusions gives, except for $t=5$ in the even crossing case and with $y_+=\max\{y,0\}$,
	\[
	(u-1)_+(d/4-6)+(k-3u-4)_+t/36\le3t+8.
	\]
	Since $3t+8\le3d/2+11$, in the three ranges listed above we get $u\le195,54,7$, respectively. In each case $k-3u-4\ge175$, contradicting the inequality for $t\ge5$. In the exceptional case each gap contributes at least $-1/6$ by the forest transfer, so \eqref{manyforest} gives $d-k-2\ge-(k+2)/6$ and hence $d\ge5(k+2)/6$.
	
	\medskip\noindent\emph{Changing the roots.}
	Start with $R=\{A,B\}$, always adjoining ancestors of vertices in $R$. Subdivide forest gaps into unit edges as necessary. Let $g(x)$ be the distance up the forest from $x$ to $R$, and let $g_i$ denote the sum at the ends of gap $i$. Write
	\[
	w'_i=Q-l_i-g_i,\qquad \beta(p)=2(p-1)_+/3,\qquad c(p)=p-\beta(p).
	\]
	Call an omitted gap $i=xy$ bad if $w'_i+\beta(g(x))+\beta(g(y))<0$. In particular
	\[
	c(g(x))+c(g(y))\ge\delta_i+1/3
	\]
	since the two $c$-values are multiples of $1/3$ and $Q\ge d$. Thus $g_i\ge\max\{\delta_i+1,3\delta_i-3\}$, using $c(p)\le\min\{p,(p+2)/3\}$. For $i\ne AB$, \eqref{distbound} now yields
	\[
	2\delta_i\le\delta+5,\qquad
	h_i-g_i\le\min\{\delta+1,5-\delta\}.
	\]
	
	Use the following parameters. For a bad gap, $h_i\le T$, its ends have depths at most $U$, and $h_i-g_i<P$.
	\[
	\begin{array}{c|rrrrr}
		\delta&T&U&P&L&X\\ \hline
		\le2&7&6&4&5&17\\
		3&9&8&3&7&23\\
		4&10&9&2&7&25\\
		5&12&12&1&12&36
	\end{array}
	\]
	The bounds follow from the last two displays and $\delta_i\ge\delta$. They also hold for $AB$, whose end depths are zero. In the first three rows, if one end had depth $T$, the other would have depth zero and $\delta_i$ would be $3,4,4$, respectively. But then $c(T)\le\delta_i$.
	
	For the change of roots, call an edge $xy$ outside the forest, gap or chord, \emph{short} if its length $l$ satisfies $l\le L$ and $h(x)+l+h(y)\le X$. For every short edge include in $R$ the first $P$ steps from each root to its corresponding end, or the whole path if shorter.
	
	We show that for any two bad gaps some ends $x,y$, one from each gap, have a path of length less than $g(x)+g(y)$ in the forest. First take a minimum matching in \eqref{pair}. When the rounding term is one, pair the deeper end of each gap with the shallower end of the other, using original depths. Both matchings then have minimum cost. Suppose some matched distance is less than the sum of the two reduced depths. Among such pairs take one minimizing the distance minus $c(g(x))+c(g(y))$. The chosen difference is at most $1/3+\varepsilon$, since the sum of the two differences is at most $1+\varepsilon-2/3$ and any pair not considered has nonnegative difference. When $\varepsilon=0$ the chosen distance is thus at most $2(U+2)/3+1/3$, and when $\varepsilon=1$ it is at most
	\[
	(U+2)/3+(\lfloor T/2\rfloor+2)/3+4/3.
	\]
	Taking integer parts gives at most $L$ in every row.
	
	If neither matched distance is less than the reduced depth sum, we have
	\[
	2Q+2\le l_i+g_i+l_j+g_j\le2d+2.
	\]
	Thus $Q=d$, $\varepsilon=1$, and both individual sums equal $d+1$. Since each gap is bad, its two $\beta$ terms sum to less than one, so each end has reduced depth at most two. A strict inequality in the other matching therefore also gives a path of length at most $L$. Otherwise all four distances equal their reduced depth sums. For odd $d$ this is impossible, as the parity in \eqref{pair} is that of $l_j+g_j=d+1$. For even $d$ we are in the crossing case and can choose ends in opposite trees at distance $g(x)+g(y)\le4$.
	
	Any path just obtained stays in the forest. Indeed, every edge on it outside the forest is short by $2U+L\le X$ and the triangle inequality for depths. The segment up to the first such edge must pass through $R$. Otherwise the last common ancestor of $x$ and the first end reached on that edge lies outside $R$. This ancestor must have depth greater than $P$, since we included the initial segment leading to the short edge. The first $P$ steps to $x$ are therefore in $R$, contradicting $h_i-g_i<P$. Similarly the final segment costs at least $g(y)$, leaving no room for the edge itself. This rules out the possibility of opposite trees and proves the claim.
	
	Fix one bad gap when there are at least two. Extend $R$ by one step towards each of its ends not already in $R$. For any other bad gap the shorter forest path just found avoids $R$, since a path meeting $R$ has length at least $g(x)+g(y)$. The paths from the corresponding ends to $R$ therefore share their last step. Thus $h_i-g_i$ increases by at least one for every bad gap, including the chosen one. Since $c(p)$ is increasing, no new gap becomes bad, so at most $P$ repetitions, adding at most $2P$ edges, leave at most one bad gap.
	
	Delete the forest edges in $R$. In \eqref{manyforest}, replacing $h,w_i$ by $g,w'_i$ and summing over surviving forest chords increases the right side by the length of the deleted portions of forest gaps plus twice the number of deleted chords. Indeed a deleted forest gap now contributes zero instead of its length in the endpoint count, and a deleted chord no longer contributes the subtraction of two in $2(g(v)-1)$. Deduct this correction by allowing $4P$ for the repetitions and $2b$ per short edge $xy$, where $b=\min\{P,h(x)\}+\min\{P,h(y)\}\le2P$.
	
	Outside the crossing case the reserved terms, after the deductions for short reserved edges, give at least
	\[
	\min\{d-2-4P,\ d-\delta-4-4P,\ 2d-2X-4P\}.
	\]
	The first bound covers a reserved unused chord. If $e,f$ were reserved, $w'_e,w'_f$ together gain at least $2(h(a)-g(a))$ from their ends $z,x$. When $g(a)>0$ the reserved chord survives with cost at least $2g(a)-2$. When $g(a)=0$ the gains alone cover $2h(a)$. This gives the second bound if at most one of $e,f$ is short. If both are short, each gives at least $d-X-b$ after deduction since the end depths decrease by at least $b$ in total.
	
	Set aside the reserved gaps, the gaps assigned to a reserved chord, and the one possible bad gap, at most five gaps in all. Each unreserved gap set aside has $w'_i\ge-7$. If short, it gives at least $d-X-2P$ after deduction. All other gaps receive $\beta(g(x))$ at each end $x$ of positive reduced depth, from the chord previously assigned there. An assigned forest chord survives by closure under ancestors. Every surviving unreserved forest chord with child depth $p\ge2$ retains at least
	\[
	2(p-1)-2\beta(p)-\beta(p-1)=2/3.
	\]
	An unused chord that is not short retains at least $d-2-2(d+6)/3$ by the depth bound. If $\delta\le4$, this improves to $(d-16)/3$.
	
	All gaps receiving transfers are nonnegative before deductions. For an unreserved short gap not set aside, the contribution after deduction is at least
	\[
	d-l-(X-l-b+4)/3-2b\ge d-(2L+X+10P+4)/3.
	\]
	A short unreserved unused chord gives at least $d-2-2(X-2+4P)/3$. Indeed its two transfers total at most $2(X-2-b)/3$, since the sum of the reduced depths is at most $X-1-b$ and any positive depth allows a subtraction of one. In the first three rows of the table both bounds are at least $d-24$. In the last row we have $d\ge5(k+2)/6$.
	
	Thus every unreserved short edge or unused chord contributes at least $\lambda$, where $\lambda=1$ for $26\le d\le27$ and $\lambda=4$ for $d\ge28$. For a short gap set aside we count this contribution after allowing a loss of seven, since $d-X-2P+7\ge\lambda$. The total of all nonnegative contributions, including these, is at most $67$. Indeed outside the crossing case it is at most
	\[
	\max\{2+8P,\ \delta+4+8P,\ 2X+8P-d\}+3\cdot7\le67
	\]
	by the first three rows. In the crossing case the bound is $4P+7-3\le20$.
	
	In the crossing case with even $d$, the left side of \eqref{manyforest} is at most $d-k-2$, whence $d\ge k-21$. No short gap is possible, since each would give at least $d-X-2P>20$. Every gap other than $AB$ that is not set aside gives at least $\delta_i-g_i/3-4/3\ge(2\delta_i-11)/3$. A bad gap already has $\delta_i\le5$. Thus every omitted gap has $\delta_i\le35$. By \eqref{pair} any two admit a matching of cost at most $72$. Its paths stay in the original trees, since every edge outside the forest has length at least $d-35>72$. The other matching must cross between trees and costs more. This proves \eqref{regular}. On either side of a tree edge, $v$ marks and $c$ internal chords leave $v-1-c$ internal forest gaps. Of the $2v$ gap ends, therefore, $2c+2$ are omitted if the cut edge is a chord and $2c+1$ otherwise. Thus \eqref{median} counts each chord twice and each forest gap at least once, whence $n+2k\le(k+2)d+2$, a contradiction.
	
	In every remaining case $Q=q+2$. Let $s$ count the unreserved edges that are short or are unused chords, counting each only once, and let $J$ count surviving unreserved forest chords of reduced child depth at least two. Then
	\[
	u\le s+1,\qquad \lambda s+2J/3\le67,\qquad |R|\le26+8s.
	\]
	Indeed there are at most $s+2$ short edges and therefore at most $24+8s$ deleted forest edges.
	
	\medskip\noindent\emph{Completing the selection.} We now return to $k\ge2\,000$, with $k\ge6\,200$ when $26\le d\le27$. Select every child of reduced depth one on a surviving unreserved chord if it has no other chord. Its label lies in $R$. A surviving forest chord to a deeper child or a reserved forest chord spoils at most one candidate, at its parent, and an unused chord spoils at most two. Hence
	\[
	S\ge k-(24+8s)-3u-2J-2\ge k-230-(11-3\lambda)s.
	\]
	At most $26+8s+2J+2+2u$ marks remain unselected, since each such mark outside $R$ meets a deeper, reserved or unused chord. A gap between selected marks is omitted, as their reduced depths are equal and positive. Unless short or set aside, each such gap of length different from $q$ contributes at least one, since both reduced depths are one and no transfer is made. Allowing separately for all $s$ short unreserved edges gives
	\[
	B_1\le26+8s+2J+2+2u+5+s+67-\lambda s-2J/3
	\le236+(11-3\lambda)s.
	\]
	Each run of six selected marks with five gaps of length $q$ gives a central gap. Thus there are at least $S-5B_1$ central gaps. For $d\ge28$ this gives at least $590$ central gaps. For $26\le d\le27$ it gives at least $1\,574$ since $s\le67$. In either case $u\le68$. Among any $l\ge1$ labels at most $l-1+u$ chords join two of them, since the forest is acyclic.
	
	\Needspace{6\baselineskip}
	\medskip\noindent\emph{Distances between labels.}
	For $d=5$ we assume that no vertex has eccentricity at most three and use only the chosen central gaps with distinct labels. Call the ends of the central gaps under consideration \emph{guarded}. In a run of four marks defining a central gap, take a guarded mark facing either neighbor, or an outer mark facing inwards. The vertex $r-1$ steps from the mark in that direction is its \emph{test vertex}. From there a first chord at the mark leads to its label in $r$ steps. Using the chord at the neighbor it faces leads to that label in $r+1$ steps. Any other first chord costs at least $r+3$ steps, since the gap behind the mark and the gap beyond the neighbor both have length at least three.
	
	Between two such test vertices at cycle distance greater than $d$, a shortest path uses a chord. If it used only one, this chord would join selected marks, since using any other end would cost at least $(r+3)+r-1>d$ steps. Thus the first and last chords are distinct. For even $d$ the original labels must coincide. For odd $d$, if the original labels are distinct and nonadjacent, the label of the neighbor faced at one end must equal the original label at the other.
	
	Choose one guarded mark for each label occurring at a guarded mark, and let $l$ count them. Their spacing is at least $q$, so at most $l$ pairs are within $d<2q$ cycle steps. For other pairs compare clockwise test vertices, which preserve cycle distance. If the labels are nonadjacent, the next clockwise mark at one representative carries the other label, accounting for at most $l$ pairs. Since at most $l$ cycle edges join these labels, we have $\binom l2\le3l+H_0$, where $H_0\le H$ counts the chords between them.
	
	There exist two central gaps whose unordered pairs of labels agree and whose midpoints are at cycle distance at least $3q+6$. The two labels in the pair may coincide. If no such gaps existed, all midpoints corresponding to any fixed pair of labels would lie on an arc of length $3q+5$. Indeed, the two extremes on opposite sides of any one midpoint must be within that distance through it, by $n>15d$. As midpoints are spaced at least $q$ apart, each pair occurs at most $1+\lfloor(3q+5)/q\rfloor$ times. This is at most five, and at most four for $q\ge7$. For $d\le25$ we have $l\le7+\sqrt{2H}$, so the total number of central gaps would be at most
	\[
	5\left(\binom l2+l\right)\le5H+140+20\sqrt{2H}\le9H+190 .
	\]
	For $d\ge26$, we have $H_0\le l-1+u\le l+67$, whence $\binom l2\le4l+67$ and $l\le16$. The number would then be at most $4\left(\binom{16}2+16\right)=544$. These bounds contradict the respective lower bounds of more than $190+9H$ and at least $590$ central gaps.
	
	Denote the two labels by $A,B$. Extending each of the two gaps by $d$ steps at each end gives arcs of length at most $q+2d\le3q+4$, separated by at least two steps. Thus for any vertex $z$, or for any two consecutive vertices, the same occurrence can be chosen with both marks more than $d$ cycle steps from all the chosen vertices.
	
	If $d$ is even, compare the two inward-facing tests of one occurrence with either inward-facing test of the other. This gives $A=B$. Whenever $A=B$, we have $d\ne5$ and this vertex has eccentricity at most $d-r$. Indeed, given $z$, take the distant occurrence just described. From either inward-facing test vertex a shortest path to $z$ must use a first chord at one of the two ends of the gap, since any other first chord costs at least $q+r>d$ steps. This reaches $A$ after at least $r$ steps. For even $d$, a breadth-first tree from $A$ now has depth at most $r$. The path count for small diameters gives $n\le2r+1+qk$, a contradiction.
	
	Let $d$ be odd. If no vertex has eccentricity at most $r+1$, then $A\ne B$. Orient both gaps from the mark $x$ of label $A$ to the mark $y$ of label $B$. Let $U,V$ be the preceding and following labels, respectively. If $U\notin\{A,B\}$, compare the preceding mark facing $x$ with the $B$-mark of the other occurrence facing its $A$-mark. The test vertices are $q+1/2$ and $1/2$ steps from their respective midpoints, so they are more than $d$ cycle steps apart. Both alternative labels are $A$. Hence $U$ is adjacent to $B$. Likewise $V\notin\{A,B\}$ implies $V$ is adjacent to $A$.
	
	Given $z$, take a distant occurrence as above. Maximizing distance to $z$ along this gap as in Lemma~\ref{gaptest} yields $\dist(x,z)+\dist(y,z)\le2d+1-q=d+3$. Suppose $a=\dist(A,z)$ and $b=\dist(B,z)$ satisfy $a+b>d+1$. Then $a,b\ge2$. A shortest path from $x$ to $z$ cannot use its first chord at $y$ or beyond either neighbor, since $q+1+b>d$ and $q+3+1>d$. Likewise for $y$. Thus
	\[
	\dist(x,z)=\min\{1+a,d-1+\dist(U,z)\},\quad
	\dist(y,z)=\min\{1+b,d-1+\dist(V,z)\}.
	\]
	Neither $U$ nor $V$ equals $z$ by the adjacency just proved. Since $2+a+b>d+3$, some second term must improve on the first, say at $x$. It must equal $d$, so $a=d$. Since $2d>d+3$, the other minimum is $1+b\le3$, whence $b=2$. Also $z$ is adjacent to $U$, which is adjacent to $B$ since $a=d$ and $b=2$. The other case is symmetric. Thus
	\[
	\dist(A,z)+\dist(B,z)\le d+1
	\]
	except at vertices with distances $2,d$ in either order. Consecutive exceptions with the same nearer root share a neighbor adjacent to that root, as the same occurrence works for both.
	
	\medskip\noindent\emph{The two cases for odd $d$.}
	First let $a$ have eccentricity at most $r+1$. In $G-a$ take a breadth-first forest of depth at most $r$ from $S=N_G(a)$. On $P=C-a$ mark precisely the roots and the children on forest chords. Both ends of $P$ are roots. If $u$ chords of $G-a$ lie outside the forest, then there are $k+2-u$ marks, as $|S|-2$ chords meet $a$. In a gap of length $\ell$ between successive marks of depths $i,j$, each interior parent path follows $P$ to an end. Thus at position $t$ the depth is $\min(i+t,j+\ell-t)$, with maximum $\lfloor(i+j+\ell)/2\rfloor\le r$.
	
	Call the vertices at least $r$ steps along the gap from both ends witnesses. A gap of length $2r$ has one, with end depths $0,0$ or $0,1$ in either order. A gap of length $2r+1$ has two and ends at roots. All witnesses have depth $r$, hence distance $r+1$ to $a$. A shortest path between any two therefore avoids $a$. If $W$ counts witnesses and $D=qu+\sum_{\ell<q}(q-\ell)$, summing lengths yields $n-2=q(k+1)+W-D$. We show that after discarding at most $D$ witnesses at most six remain.
	
	Discard all witnesses in a gap with an interior parent of a chord child of depth at least three. Charge one unit to each gap incident with that child, which is internal on $P$. This covers both possible witnesses, and fits the shortfalls even if charged at both ends, since $q-\ell\ge i+j-2$.
	
	Next discard witnesses in remaining gaps whose interiors meet unused chords. For $q\ge5$ each chord pays for up to four witnesses. For $q=3$ join affected gaps when a single unused chord meets both interiors. A component on $v\ge3$ gaps uses at least $v-1$ chords and $3(v-1)\ge2v$. An isolated gap costs at most two. Thus the only shortfall occurs for two gaps of length five with just one unused chord meeting either interior.
	
	In such a pair discard three witnesses. If a chord end is next to a gap end, keep the farther witness in that gap, which cannot use the chord within two steps. Otherwise both chord ends are witnesses. Keep the other witness of one gap. Its ball of radius two in $G-a$ then gains only the opposite chord end $z$. This vertex has depth two, no forest child and no other chord. Both its path neighbors lie inside the discarded gap.
	
	Consider the balls of radius $r$ of the survivors in $G-a$. Apart from a possible extra vertex $z$, each ball lies in its gap and in marked children of depth two. Indeed a gap end can be reached along the gap only at the last step. By the first discard, a forest chord leaving the interior leads from a vertex of depth one next to a root to a child of depth two. It too can be used only at the last step. The second discard accounts for unused chords. Each mark lies in at most two balls. A mark of depth zero or one occurs at most once on each side. A mark of depth two can occur only via its unique forest parent, which lies inside one gap, and only one witness there can reach the child in $r$ steps.
	
	For each unused chord between marks and each length-one gap with end depths at most two, discard witnesses whose balls contain one fixed end. The cost is at most two, covered by $q$ or $q-1$, respectively. Neither was used earlier.
	
	Survivors in vertex-disjoint gaps have disjoint balls by this description. Since their distance in $G-a$ is at most $2r+1$, some edge joins the balls. It cannot meet a gap interior. A path edge leaving that interior reaches its own gap end, and a forest chord reaches a child whose only parent lies there. An unused chord from a surviving gap can only reach the discarded gap in its pair. The extra vertex $z$ has both path neighbors there and no other chord. Hence the edge joins marks and, by the last discard, is a forest chord. Neither end has depth two, as such a mark has its parent inside its own gap and its children at depth three. Thus it joins a root at one gap end to a depth-one end of the other gap.
	
	If $w>0$ witnesses remain, let $a_1,\ldots,a_m\in\{1,2\}$ count them in their gaps in path order. Pairs from disjoint gaps number at most $2|\{i:a_i=1\}|$, since only a gap with one survivor can have a depth-one end, and its parent lies in at most two balls. Intersecting gaps are equal or consecutive. Since $\sum_{i<m}a_i a_{i+1}\le\sum_i a_i^2-1$ by $2xy\le x^2+y^2$,
	\[
	\binom w2\le 2|\{i:a_i=1\}|+\sum_i\binom{a_i}2+\sum_{i<m}a_i a_{i+1}\le3w-1.
	\]
	Hence $w\le6$, proving $W-D\le6$ and $n\le q(k+1)+8=qk+d+6$, a contradiction for either parity of $k$.
	
	It remains to treat the two roots $A,B$ found above. By the distance sum bound and its exceptions, $h(v)=\dist(v,\{A,B\})\le r+1$, with equality only when both distances are $r+1$. Take a shortest path forest $F$ from $A,B$, preferring a cycle edge whenever possible. Treat every vertex as a mark. With $Q=d$, the left side of \eqref{manyforest} is $qk+2d-n$. On the right each unused chord costs $q$, each forest chord with child depth $p$ costs $2(p-1)$, and each omitted cycle edge $e=xy$ contributes $w_e=(r-h(x))+(r-h(y))$.
	
	We cover all but at most two negative units on omitted edges by chord costs. We may designate one chord in advance to receive at most two charges. A vertex of depth $r+1$ with a chord parent has two units, since it has no children. Charge both to that chord. At each other vertex of depth $r+1$ charge its single unit, if possible, to a chord of unequal end depths whose deeper end is reached by a strictly descending cycle path of length possibly zero. Exclude forest chords to roots. Each chord receives at most two charges, since the descent has fixed length and two directions. A chord charged twice at its child receives no further charge, as its child already has depth $r+1$.
	
	From each uncharged vertex choose a shortest path to each root. Both paths descend at every step. By the first rule the first $r$ edges lie on $C$, and any final chord belongs to $F$. The paths must start in opposite directions. Otherwise they reach the same depth-one vertex with a deeper cycle neighbor. It has at most one cycle edge to a root, preferred as parent if present, and otherwise only its parent chord is allowed. Thus both directions descend for $r$ steps. Two uncharged vertices are at least $2r$ cycle steps apart, since a shorter arc would force opposite descents on one edge.
	
	For each chord with both ends of the same depth at least two, charge any remaining unit within $r-1$ cycle steps of either end, at most one per end by separation. With both ends at depth one charge units at cycle distance $r$ from one fixed end, at most two. For each chord of unequal depths with shallower end of depth at least two, except the designated chord, charge any remaining unit within $r-1$ cycle steps of that end, at most one. These charges fit the costs, since an unused chord costs at least three and a forest chord eligible for the last charge costs at least four.
	
	A shortest path between two still uncharged vertices avoids the roots, as $2r+2>d$. If its first chord follows $i<r$ cycle steps, the rules force it to ascend from depth $r+1-i$ along the designated chord. This cannot happen from both ends, as both vertices would be within $r-1$ cycle steps of the same shallower end. Thus the last $r$ steps lie on $C$ and start at depth one. Since each step changes depth by at most one, the path has length at least $i+1+(r+1-i)+r>d$. Otherwise any chord must join the depth-one vertices reached after $r$ steps from both ends, also excluded by the charges. Thus every pair has cycle distance between $2r$ and $d$. Since $n>3d$, the extremes within $d$ steps on either side of a fixed vertex of this set must be within $d$ steps through it. All lie on an arc of length at most $d<4r$, so at most two units remain.
	
	Now \eqref{manyforest} yields $n\le qk+2d+2$, as required for even $k$. For odd $k$ we must save $d-4$ more units. If any chord is unused, designate it to save at least $q-2=d-4$.
	
	Otherwise there are $k+2$ omitted cycle edges. By cut parity some such edge $e=uv$ lies in one tree, say that of $A$. If both ends are exceptional, they have depth two and share a neighbor of depth one. At least one edge to it is a chord, as $C$ is not a triangle. Designate this chord of cost two. It can be charged only via a descent to its deeper end, in at most one direction since $e$ joins equal depths. This saves one unit besides $w_e=d-5$.
	
	In every other case choose $z,f,a$ as in \eqref{firstomitted}. We have $\dist(z,B)-h(z)\le w_e+2$. Indeed a nonexceptional end of maximum depth yields at most $d+1-2\max\{h(u),h(v)\}$. If the strictly deeper end is exceptional, the depths are two and one, and that end yields $d-2=w_e+2$. Thus \eqref{firstomitted} implies $w_e+w_f+2h(a)\ge d-2$.
	
	Cancel charges for negative units on $e,f$, retaining both edge terms in full. We can also retain $2h(a)-2$ units of chord cost. This is immediate if $a=A$. If the tree path in \eqref{firstomitted} contains a chord, designate it. Its child depth is at least $h(a)+1$ and it receives at most two charges. Otherwise designate the parent chord of $a$.
	
	In the last case the whole cost remains. Indeed, after the first edge of any descending cycle path to $a$, each edge belongs to $F$, as the preceding cycle neighbor is deeper and the next is the preferred parent. Thus a descent from depth $r+1$ either starts at an end of the tree path or enters it through $e$ or $f$ at the first step. In both cases the starting unit lies on $e$ or $f$ and was canceled. If $a$ itself has depth $r+1$, both units lie on $e,f$.
	
	Since at most two units outside $e,f$ remain uncovered, \eqref{manyforest} yields
	$qk+2d-n\ge w_e+w_f+2h(a)-2-2\ge d-6$.
	Thus $n\le qk+d+6$ also for odd $k$. This finishes the case $k\ge2\,000$.
	
	\subsection{Fewer than \texorpdfstring{$2\,000$}{2000} chords}\label{sec:metric}
	Now $4\le k<2\,000$, so $6\le m\le2\,000$ and $d\ge2\,500$ by \eqref{scale}. In particular $d+1>k$, so for even $d,k$ the second expression in the maximum in \eqref{finite} is larger. The bounds to be proved are
	\[
	md-2m+6\quad(k\text{ even}),\qquad
	md-m+2\quad(k\text{ odd},\ d\text{ even}),\qquad
	md-2m+8\quad(k,d\text{ odd}).
	\]
	
	\Needspace{11\baselineskip}
	\medskip\noindent\emph{The possible arrangements of gaps.}
	We designate certain gaps as \emph{short} and call the others \emph{long}. The designation here is independent of the one used to change roots. Contract each component of chords and short gaps to a vertex, retaining all long gaps. We use the same name for a component and its contracted vertex. We shall obtain one of the following arrangements.
	\begin{enumerate}
		\item $m$ gaps between $A,B$, all called regular.
		\item $m$ loops at one vertex.
		\item $m-1$ regular $AB$ gaps and three gaps $AX,XX,XB$.
		\item $m-2$ regular $AB$ gaps, two $AX$ gaps and two $BX$ gaps.
	\end{enumerate}
	We claim that in the original graph every shortest path between marks in the same component stays in that component. Between two $AB$ gaps, $A\ne B$, the matching within the two components is strictly cheaper. In forms 3 and 4 every shortest path from $A$ to $X$ uses an $AX$ gap, and similarly for $B$. In form 4, between a regular gap and an $AX$ gap the matching pairing their $A$ ends is strictly cheaper, and likewise for $BX$.
	
	\medskip\noindent\emph{The arrangements for $4\le k<200$.}
	Here $m\le200$. Set $D=d+1$ and take $B_0$ from Lemma~\ref{shapes}. For $m=6$ we have $B_0=1\,331$. For $8\le m\le200$ we have
	\[
	B_0=(3m-7)\left(1+\frac{3m}{m-6}\right)
	=12m+26+\frac{198}{m-6}\le2\,428,
	\]
	since the last function is convex and its maximum on the interval occurs at an endpoint. Hence
	\[
	10mB_0\le10\cdot200\cdot2\,428=4\,856\,000<5000000\le n\le md ,
	\]
	so $D>10B_0$.
	
	Contract all chords in the weighted graph of marks, keeping the gaps at their original lengths. The resulting metric multigraph has diameter at most $D$, since every point was within half a step of a vertex. Its total length is $n$ and its rank is at most $k+1\le m$. Each contracted component with $p$ marks has degree $2p\ge4$. As $n$ exceeds its proposed bound by at least one, $mD-n$ is at most $3m-7,2m-3,3m-9$, respectively. Thus Lemma~\ref{shapes} applies with $T=3m-7$.
	
	Use the notation of Lemma~\ref{shapes}. Write $H=P'/2$. Except for a possible nonroot $a$ of degree four, the sum of all nonroot depths is at most $H$, since each coefficient in $P'$ is at least two. The total forest length excluding the parent edge of this exceptional vertex is at most $H$. We use $H\le B_0/2$, $b\le B_0/6$ and $k\le B_0/8$, the last since $B_0\ge4T=12m-28\ge8(m-1)$.
	
	\medskip\noindent\emph{Forms 1 and 2.} First suppose there is no such exceptional vertex or that $h(a)\le5B_0/4$. Temporarily take all forest gaps as short. Together with the chords they have total length at most $2B_0$. For an unreserved omitted edge $i$, there is at most one incidence at the exceptional vertex by the two directions in Lemma~\ref{shapes}. Hence $h_i\le P'+5B_0/4$, so
	$l_i\ge D-9B_0/4$.
	If its ends belong to the same tree and the roots are distinct, testing against $AB$ gives
	\[
	\dist(A,B)\le\delta+\sigma_i+2h_i
	\le b+P'+\sigma_i+5B_0/2<4B_0
	\]
	in the chord-contracted metric. Here $h_i\le H+5B_0/4$, since at least one end has depth at most $H$. Thus some omitted edge crossing between the trees has length less than $4B_0$. If no reservation was made, this is impossible, so we have form 1 or 2.
	
	Suppose $e,f$ were reserved. Necessarily $f$ crosses between the trees. Otherwise $w$ belongs to the tree of $A$ and differs from $a$, which the path has already visited. Then $h(w)\le H$, and a crossing edge has length at most $2H+B_0-P'=B_0$ by the bound on the suffix from $w$, which is impossible since no other crossing edge was reserved. Moreover
	\[
	D-3B_0\le l_e+l_f\le D+b .
	\]
	Indeed the lower bound follows by subtracting from $n\ge mD-T$ the forest length and the other $m-1$ omitted lengths, each at most $D+b$. For the upper bound use the reservation inequality and $h_e+h_f\ge2h(a)$.
	
	If $l_f\le4B_0$, include $f$ among the short gaps. This gives form 2. The forest and the chords, together with $f$, give routes of length at most $6B_0$ between any two marks. Every unreserved omitted gap has length at least $D-9B_0/4>6B_0$. The gap $e$ has length at least $D-7B_0>2B_0$, so its ends in the same tree are joined more cheaply by the forest and chords alone. Hence shortest paths within the component stay there.
	
	If $l_f>4B_0$, the preceding test excludes every unreserved omitted gap in one tree, as every crossing costs more than $4B_0$. Include $e$ among the short gaps, regardless of its length. This gives form 1, with one unicyclic component. The internal routes in the two components have combined length at most $2B_0$ using the forest and chords. Every crossing costs more than $4B_0$, proving the internal shortest path claim and the strict matching comparison. The same argument applies without a reservation, since all omitted gaps then have length at least $D-9B_0/4$.
	
	\medskip\noindent\emph{Forms 3 and 4.} It remains that $a$ is a nonroot of degree four and $h=h(a)>5B_0/4$. Every other nonroot has depth at most $H<h$, so $x=y=a$. Take $X=a$, and declare all forest gaps except its parent edge short. Together with the chords their length is at most $U=H+k\le5B_0/8$. Every nonloop edge at $X$ has length at least $h-H>U$, and all long edges not incident with $X$ have length at least $D-B_0$ by $h_i+\sigma_i\le P'+\sigma_i\le B_0$. In the metric obtained by contracting only chords, $\dist(A,B)\ge\min\{D-B_0,2h\}$, since a route through $X$ has length at least $h$ on each side and any other route must use an omitted edge off $X$. This excludes any unreserved omitted edge off $X$ in one tree, since the same test would give $\dist(A,B)\le b+2B_0$. The edge $f$ cannot be a loop, since it belongs to a shortest path. If $w$ were in the tree of $A$, the suffix bound would imply $\dist(A,B)\le2H+B_0-P^{\prime}=B_0$. Thus $w$ belongs to the tree of $B$. Hence $f$ is an $XB$ gap. If $e$ is a loop, this gives form 3. Otherwise there are $m-2$ regular gaps, an even number. As the degree of $B$ is even, the last incidence at $X$ goes to $B$, giving form 4.
	
	Every edge at $X$ has length at most $D+b-h$. Indeed, by the reservation inequality $l_e+h_e+l_f+h_f\le D+b+2h$, and both $l_e+h_e,l_f+h_f$ are at least $2h$, since the other end has distance to the roots at least $h$ minus the edge length. This bounds $e,f$ and gives $2h\le D+b$, bounding the parent. The remaining edge, if any, has $\sigma_i\ge-b$. A direct route from $A$ to $X$, even together with an internal path in $B$, costs at most $D+b-h+U$. A route via a regular $AB$ gap costs at least $D-B_0+h-H$, strictly more since $2h>5B_0/2$. Internal shortest paths stay in their components as above. If $e$ is a loop at $X$, the degree-four vertex $X$ represents two marks joined by a chord. The loop is a gap between them and is longer than their chord. Finally, when matching a regular gap to an $AX$ gap, the alternative pairing uses a route between $A,B$. If this route uses a regular gap, the same strict comparison applies. Otherwise it already uses a $BX$ gap and the alternative costs at least the shortest $BX$ length plus $2(h-H)$, whereas matching within $A$ costs at most the shortest $BX$ length plus $U$. This proves the classification and the distance comparisons.
	
	\Needspace{6\baselineskip}
	\medskip\noindent\emph{The arrangements for $200\le k<2\,000$.}
	Now $200\le k<2\,000$ and $d\ge2\,500$. Use the forest on the original marks and the estimates of Section~\ref{sec:many} through the change of roots. Thus $|\delta|\le5$, and for any omitted gap $i$ other than $AB$ we have $h_i\le\delta_i+7$. In the crossing case the argument there giving $\delta_i\le35$ applies for either parity of $d$, since $d\ge2\,500$. We have form 1 with the two forest trees as components. Every mark has depth at most $42$, since each leaf meets an omitted gap and the depth increases towards the leaves. In particular, a route inside a tree costs at most $84$, whereas any crossing costs at least $d-35$. Hence shortest paths within each tree stay there, and the matching within the two trees is strictly cheaper.
	
	Suppose we are outside the crossing case. The lower bound on the reserved terms, less $4P$ for the repetitions and at most $21$ for the other negative terms, gives
	\[
	(Q-2)k+2Q-n\ge d-67.
	\]
	If $k$ were even, the bound $n>(d-2)k+2d+2$ would make the left side at most $k-1$, a contradiction. Hence $k$ is odd and $m=k+1$. Each unreserved edge outside the forest that is short in the sense of the change of roots, or is an unused chord, would contribute more than $67$ by the estimates there, since $d\ge2\,500$. Thus there is no such edge. Either $u=1$ with its unused chord reserved, or $u=0$ with $e,f$ reserved. Write $C_*$ for the reserved chord if there is one. From now on we use the term short for gaps to be contracted together with the chords.
	
	Call a mark ordinary if it meets an unreserved forest chord. Withhold the transfers from any one such chord, with child $v$. This affects at most three gaps, each still contributing at least $-7$. Hence $2(g(v)-1)_+\le67+3\cdot7$, so $g(v)\le45$. Since the initial paths in $R$ have depth at most $P$ and at most $P$ repetitions each increase the maximum depth by at most one, both ends of every such chord satisfy
	\[
	g(v)\le45,\qquad h(v)\le45+2P\le55.
	\]
	Every unreserved omitted gap has $w'_i\le67$, since transfers are nonnegative, and therefore $\delta_i\le67+g_i$.
	
	When $u=0$, let $S_*$ be $w'_e+w'_f$ plus the contribution of the reserved forest chord if present, before deductions. We have $S_*\le d+69$, since the repetitions cost at most $16$, each reserved gap costs at most $16$ in deductions, and at most three other gaps can each cost seven. Retaining $\Delta=\dist(y,B)-h(y)$ on the right of \eqref{firstomitted} gives $S_*\ge d-\delta-4+\Delta$, by the reservation argument. Consequently
	\[
	\Delta\le100,\qquad l_e+l_f\ge d-100-g_e-g_f.
	\]
	
	Only the ends of $C_*$ can fail to be ordinary. If this chord exists, let $t$ be the smaller of their depths. Suppose first that $t>220$. These two marks, denoted together by $X$, meet no other chord. Neither can have a forest child outside $X$, and a gap joining them cannot belong to the forest since its length exceeds one. Deleting $X$ thus leaves the two rooted trees, with one parent gap at $X$ if $u=0$ and two if $u=1$.
	When $u=0$, we claim that the last common ancestor $a$ of $z,x$ lies in $X$. Otherwise $h(a)\le55$. The child $v$ on $C_*$ has depth $t+1$ and $h(v)-g(v)\le2P\le8$. In particular the chord survives. Since $w'_e+w'_f\ge w_e+w_f\ge d-\delta-2-2h(a)$, we obtain
	\[
	S_*\ge d-7-110+2(t-8)=d+2t-133>d+69,
	\]
	a contradiction. Hence $a\in X$, so $z,x$ also lie in $X$. It follows that the parent gap joins $X$ to the tree of $A$. The gap $f$ cannot join the two marks of $X$, since a shortest path uses their chord instead.
	
	\medskip\noindent\emph{Forms 1 and 2.}
	Suppose $C_*$ is absent or $t\le220$. Keep all forest gaps short. Every depth is at most $221$, and at most two exceed $55$. Thus the sum of the two tree diameters is at most $2\cdot221+2\cdot55\le560$, and every unreserved omitted gap has $\delta_i\le67+2\cdot221\le510$.
	
	Suppose $u=1$. If $C_*$ joins the trees, contracting it gives form 2, with internal distances at most $561<d-510$. If $C_*$ lies in one tree, testing an omitted gap in one tree against $AB$ would require a crossing path of length at most $510+7<d-510$. Thus all omitted gaps cross, giving form 1. The distance comparisons follow since each crossing costs more than $560$.
	
	Suppose $u=0$. Then $f$ crosses between the trees, since otherwise its end $y$ in the tree of $A$ would satisfy $\dist(y,B)\le221+100$, too little to use any crossing gap. As any reserved chord is in the tree of $A$, now $y$ is ordinary and
	\[
	l_e+l_f\ge d-100-3\cdot221-45\ge d-810 .
	\]
	If $l_f>520$, testing against $AB$ rules out any unreserved omitted gap in one tree, since every crossing costs more than $520$. Include $e$ among the short gaps. This gives form 1 with one unicyclic component. A path leaving a component and returning, or a matching across the two components, costs more than $2\cdot520>560$. If $l_f\le520$, include $f$ instead. Then $l_e\ge d-810-520>560+520$, and all unreserved omitted gaps are also longer than $560+520$. Thus we have form 2 and shortest paths between marks stay in the component.
	
	\medskip\noindent\emph{Forms 3 and 4.}
	It remains that $t>220$. Keep all forest gaps short except the parent gaps at $X$. Use $A,B$ also for the resulting two trees off $X$. Each has diameter at most $110$. Every omitted gap off $X$ has length at least $d-157$, since $67+2\cdot45=157$. Every gap from $X$ to either tree has length at least $t-55$. Consequently the distance between the roots is at least $\min\{d-157,2t\}$, since each mark of $X$ has depth at least $t$. No omitted gap off $X$ lies in one tree, as testing it against $AB$ would bound the distance between the roots by $55+157+7$. If $u=0$, then $y$ belongs to $B$, since otherwise $\dist(A,B)\le2\cdot55+100$ by the bound on $\Delta$. Thus $X$ has a gap to each tree.
	
	For $u=1$ the latter assertion holds as well. Otherwise, say $X$ has no gap to $B$. Test an omitted gap $i$ incident with $X$ against $AB$. In the matching, let its ends $v,w$ be paired to $A,B$, respectively. Reaching $B$ requires an omitted gap off $X$, so
	\[
	h(v)+d-157\le\delta_i+7\le h(v)+h(w)+74.
	\]
	This is impossible since $2h(w)\le d+6$. There are $k+2-u$ omitted gaps and $1+u$ parent gaps at $X$, hence $m+2$ long gaps in all. If there is a loop at $X$, one gap joins $X$ to each tree and $m-1$ regular gaps remain, giving form 3. Otherwise there are $m-2$ regular gaps. Since $m-2$ and the degrees of $A,B$ are even, each tree has an even number of gaps to $X$. Thus each has two, giving form 4.
	
	Finally, an $AX$ or $BX$ gap has length at most $d+7-t$ by \eqref{distbound} if omitted, and otherwise at most $t+1\le d+7-t$ since $2t\le d+6$. Leaving and returning to a component cannot shorten internal paths, and the matching within $A,B$ is strictly cheaper between regular gaps, as each gap leaving a component costs at least $\min\{d-157,t-55\}>110$. A loop at $X$ is longer than the chord there. A direct route from $A$ to $X$, even together with an internal path in $B$, costs at most $d+7-t+221$. A route via a regular gap costs at least $d-157+t-55$, strictly more since $2t>440$. The same holds with $A,B$ exchanged. For the comparison in form 4, the alternative matching between a regular gap and an $AX$ gap uses a route between $A,B$. If it uses a regular gap, the preceding comparison suffices. Otherwise its total cost is at least the shortest $BX$ length plus $2(t-55)$, whereas matching within $A$ costs at most the shortest $BX$ length plus $221$. This proves all the distance comparisons.
	
	\medskip\noindent\emph{Counting in the original graph.}
	In each component its \emph{visits} are the paths left by deleting chords, including isolated marks. Each visit has two ends of long gaps, called terminals, counted separately even at the same mark. A component with $p$ visits has degree $2p$ after contraction. Contracting its visits leaves a connected graph on $p$ vertices whose edges are its chords.
	
	Contracting a component of rank $s$ decreases the rank by $s$. The original rank is $k+1$. Form 1 has rank $m-1$, and the other three forms have rank $m$. Thus all components are trees except possibly one unicyclic component, which can occur only in form 1 for odd $k$. For two $AB$ gaps $i,j$, let $a_i\in A,b_i\in B$ denote the two ends of $i$ and $l_i$ its original length. Then \eqref{pair} gives \eqref{regular} with $D(\cdot,\cdot)$ now denoting internal distances in $A,B$. When both components are trees we use the notation of Lemma~\ref{trees} for rows, columns, medians and the integers $z_i$.
	
	A bridge has positive terminal counts on both sides. They are even for a chord (whole visits on either side) and odd for a short gap (one visit split). In all sums below we pay two traversals of each chord bridge and one of each short bridge, unless an exception is stated. When all components are trees, these traversals and the long gaps account for $n+2k$.
	
	\medskip\noindent\emph{Gaps between two components.}
	For even $k$, form 1 is the only possible form by rank, with $A,B$ trees. Applying \eqref{median} to all gaps gives $n+2k\le md+2$. Henceforth $k=m-1$ is odd. Except in form 2 we prove $n\le md-2m+8$ for either parity of $d$. This suffices also for even $d$, since $m\ge6$ implies $md-2m+8\le md-m+2$.
	
	In form 3 the extra component $X$ consists of marks $x,y$ joined by a chord. The loop is a gap $xy$. Let the $AX,XB$ gaps meet $x,y$, respectively. Shortest routes from $A,B$ to $X$ use these respective gaps. Testing $xy$ against each regular gap gives a strict minimum, as the other matching uses the chord twice. Combine the lengths of $AX,xy,XB$ as one length paired with their outer ends. Then \eqref{regular} holds for all $m$ lengths, and \eqref{median} gives $n+2(m-2)\le md+2$.
	
	In form 4 we have $m-2$ regular $AB$ gaps. The two $AX$ and two $BX$ gaps are special. In $X$ there are two visits and just one chord. Since every mark meets a chord, each visit is a single mark. For a regular index $i$ let $P_1,P_2$ be the original $AX$ lengths plus the respective distances from $a_i$ to their $A$ ends. Define $Q_1,Q_2$ similarly in $B$.
	Testing $i$ against an $AX$ gap gives $l_i+P_j+\min Q\le2d+1$. Indeed, as proved above, matching the two $A$ ends is strictly cheaper, and a shortest path from $B$ to $X$ uses a $BX$ gap. We may omit the nonnegative distance inside $X$. Here $\min Q=\min\{Q_1,Q_2\}$, and similarly for $P$. The symmetric test gives $l_i+\min P+Q_j\le2d+1$. Taking maxima and averaging gives
	\begin{equation}\label{average}
		l_i+(P_1+P_2+Q_1+Q_2)/2\le2d+1.
	\end{equation}
	
	Use \eqref{average} on two chosen regular gaps and \eqref{median} on the others, using \eqref{regular} directly when only two remain. The right sides total $md+4$, or $md+3$ if $m=6$. Thus we need two traversals of each chord in $A,B$ and one of each short gap, allowing one unit of loss when $m=6$. Indeed these traversals together with all long gaps total $n+2(m-2)$.
	
	In either tree the averages pair each chosen terminal with each special one with weight $1/2$. Their crossing weight at a cut with $a$ chosen and $b$ special terminals on one side is $a+b-ab$, at least one if $a+b$ is odd. If the remaining load is one, a chord has $a+b$ odd and so receives its second traversal. If the load is zero, use the side with no remaining terminals. A short gap has $a+b$ odd. Only a chord cutting off whole visits can fall short. The loss is then one if $a=b=1$, and two if $a=b=2$, with no other loss.
	
	Deleting the two visits at $X$ from the cyclic list of visits leaves two paths of visits in $A,B$, with $m-2$ regular gaps as edges. Choose two non-end edges if possible. No visit then contains both a chosen and a special terminal. A cut with $a=b=2$ would require both specials in one visit, so one path is a single vertex. In that case choose the second and third edges of the other path. Their common visit lies in the tree opposite the single vertex, as the visits alternate. Hence the two chosen terminals on the side of the singleton lie in different visits, ruling out the cut.
	
	At most four edges are end edges, so this settles $m\ge8$ and also the split $0+4$ when $m=6$. Only $1+3$ and $2+2$ remain. In the former case choose the middle edge and one end edge of the longer path. Only one visit contains a chosen and a special terminal, and it can be cut off by at most one chord. The two specials in each tree are in distinct visits, one on the shorter path, so the loss is at most one.
	
	For the split $2+2$, the end visits of one path belong to $A$, those of the other to $B$, since each tree has three visits. Choose one edge per path. Only the two chosen end visits can cost one each. If any end visit is not a leaf after contracting visits, choose its edge to save one unit.
	
	Otherwise each tree consists of two singleton leaves joined by chords to the ends of its middle visit, since each mark meets a chord. Choose both edges of one path. Two leaf chords lose one each, but both middle visits are traversed twice, once by the remaining pair and once in total by the half pairs. Indeed, in one tree the remaining pair joins the two middle terminals, while the two half-weight connections across the leaves together use the middle visit once. In the other tree the remaining pair joins the two leaves, and the four half-weight connections from the middle terminals together use the middle visit once. Thus any positive middle length suffices. If both vanish, every choice loses exactly two. To have $n=6d-3$, all tests must be tight for every choice. Each regular gap has exactly one leaf end, and these are distinct. Thus $l_i+l_j+2=2d+1$ for every regular pair, forcing all four lengths equal with odd pair sum, impossible.
	
	We turn to form 1 for odd $k$. One component $A$ is unicyclic and the other $B$ is a tree. Suppose a short gap $xy$ on the unique cycle in $A$ is at least as long as its complement on that cycle. Delete this gap, which does not change internal distances. We now have trees $A,B$, $m$ gaps between them and the extra gap $xy$ of original length $s$. The terminals $x,y$ belong to distinct visits in the tree $A$.
	
	Choose a visit in $B$ whose two indices $i,i'$ both avoid the visits of $x,y$ in the tree $A$. There are $m/2\ge3$ visits in $B$ and at most two exclusions. Test $xy$ against each of the chosen gaps. A shortest path from $B$ to $A$ uses exactly one gap $j$ between them, since shortest paths within each component stay there. For the test with $i$, possibly exchanging $x,y$, we get
	\[
	s+l_i+l_j+D(a_i,x)+D(a_j,y)+D(b_i,b_j)\le2d+2 .
	\]
	If a test gives $j\ne i$ for its tested index, take that test. If both tests use their own index, average them and take the cheaper pairing to $x,y$. This gives the same bound for $j=i'$ with $D(b_i,b_j)$ omitted. In detail, the two tests have the distance terms $D(a_h,x)+D(a_h,y)$ for $h=i,i'$. Their average is the mean of the costs of the two bijections from $a_i,a_{i'}$ to $x,y$.
	
	Apply \eqref{median} to the remaining $m-2$ gaps. As above the combined cut count suffices at positive remaining load and for all short edges by parity, except possibly where the $B$ distance is omitted. In that case only the two terminals of a single visit are removed in $B$. Every short edge there still has positive load, since each end of that visit is incident with a chord leading to another visit.
	
	A chord with zero remaining load cuts off a union of visits entirely among removed terminals. In $A$ the four removed terminals occupy at least three visits, so only one complete visit can be cut off. In $B$ this is possible only when $j=i'$. In that event all four removed terminals in $A$ belong to distinct visits, since the visits of $A,B$ alternate before deletion of $xy$. A single visit can be cut off by at most one chord. Thus at most one chord in total can be missed, giving $n+2(m-2)\le md+4$.
	
	\medskip\noindent\emph{All long gaps are loops.}
	The chords and short gaps form a tree with $m$ visits. Subdivide short gaps into unit edges. Let $W$ count each chord twice and each other edge once, so $W=2m-2+n-\sum_i l_i$, where $l_i$ are the long gap lengths. Along a path the number of terminals ahead decreases strictly from one chord to the next, since contracting the visits leaves a tree with two terminals per vertex.
	
	Let $P_i$ be the path in the tree joining the terminals of gap $i$. Write $|P_i|=|E(P_i)|$ and set $a_i=l_i+|P_i|-d$. In the cheaper matching the common edges of $P_i,P_j$ are omitted and the path between them is used twice. The other matching costs more precisely when there is a common edge. Hence \eqref{pair} yields
	\begin{equation}\label{bpair}
		a_i+a_j\le
		\begin{cases}
			1+2|E(P_i)\cap E(P_j)|&\text{if they share an edge},\\
			2-2D(P_i,P_j)&\text{otherwise}.
		\end{cases}
	\end{equation}
	Equality in the second line requires both $d+a_i,d+a_j$ odd, since the sum and difference of the distances from a vertex to the ends of a path have the parity of its length.
	
	Each short edge is crossed by an odd number of paths $P_i$. Each chord separates whole visits, so the cyclic list of visits crosses its cut at least twice. Thus $E=\sum_i|P_i|-W\ge0$ and $n=md-2m+2+\sum_i a_i-E$. This settles $\max a_i\le0$ and, for even $d$, $\max a_i=1$.
	
	Choose $P=P_i$ with $a_i=M=\max_j a_j\ge1$. Identify $P$ with $[0,L]$, where $L=|P|\ge1$. Project the terminals of gap $j$ onto $P$ at $u_j\le v_j$, and let $t_j=v_j-u_j,\ w_j=t_j-a_j$. As the paths cover the weights off $P$, it suffices to prove
	\begin{equation}\label{bweight}
		\sum_j w_j\ge\text{weight of }P-6.
	\end{equation}
	
	We shall estimate the sum of the distances from $u_j$ to an interval $I$ and from $v_j$ to an interval $J$, with integer endpoints and ordered centers. At any edge of $P$ outside $I\cup J$, the number of routes crossing the cut has the parity of the terminal count on the left, since $0,m$ or $2m$ routes end there. Hence only a chord with no crossing can fall short of its weight. Then every projected pair straddles it, so exactly $m$ terminals lie on each side. By strict decrease there is at most one such chord, and none if some $t_j=0$. Thus the distance sum covers the weight of $P$ except for at most $2(|I|+|J|)+2$ units, or $2(|I|+|J|)$ if some $t_j=0$.
	
	For $j\ne i$, maximality and \eqref{bpair} imply
	\[
	w_j\ge\max\{t_j-M,M-t_j-1-\mathbf1_{\{t_j=0\}}\}.
	\]
	If $b=M-L\ge1$, use $I=\{0\},J=\{L\}$. The sum of the distances $L-t_j$ counts every edge at least once per point projection. Thus even after subtracting one for each point projection it covers the weight less two, by ignoring any one edge when there is a point projection. Since $w_i=-b$, the total loss is at most $2+b-(m-1)(b-1)\le3$.
	
	Suppose $M\le L$. Now $w_j\ge0$ by integrality, including when $M=1$ and $t_j=0$, since then $d$ is odd and equality $a_i+a_j=2$ is impossible. Let $q_j=u_j+v_j$. First suppose
	\[
	|q_j-q_h|\le w_j+w_h+2\qquad\text{for all }j,h .
	\]
	The intervals of radius $w_j+1$ about $q_j$ intersect pairwise, so they contain a common integer $Q$. For $T=M-1$ we have $|t_j-T|\le w_j+1$ for all $j$, and $T=M$ also works unless some $t_j=0$. Thus for $x=(Q-T)/2,\ y=(Q+T)/2$,
	\[
	|u_j-x|+|v_j-y|=\max\{|q_j-Q|,|t_j-T|\}\le w_j+1.
	\]
	If possible choose $T$ of parity opposite to $Q$. Taking intervals of radius $1/2$ about $x,y$ saves one per pair and proves \eqref{bweight}.
	
	Otherwise $T=M-1$, some $t_j=0$ and $M\ge2$, since $T=1$ always works for $M=1$. We may extend the integer targets $x,y$ by one in three of the four directions at a cost of six. To save one in every tight pair, both outward extensions are necessary only if tight pairs occur with $u_j<x,v_j=y$ and $u_h=x,v_h>y$. Then $a_j=a_h=M$, since $y-x=M-1$. But their paths share exactly $M-1$ edges, contrary to \eqref{bpair}. This proves \eqref{bweight}.
	
	It remains to treat a violation of the bound for $q_j,q_h$. Since $M-2\le t_j+w_j$ and $t_j-w_j\le M$, we have $|t_j-t_h|\le w_j+w_h+2$. Thus $u_j\ne u_h$ and $v_j\ne v_h$, since otherwise $|q_j-q_h|=|t_j-t_h|$. If $\{u_j,v_j\}\cap\{u_h,v_h\}=\varnothing$, each matching passes through the projections and costs at least
	\[
	(|P_j|-t_j)+(|P_h|-t_h)+|q_j-q_h|.
	\]
	Indeed, outside $P$ the two routes from each gap to its projections together cover $E(P_j)\setminus E(P)$ or $E(P_h)\setminus E(P)$, respectively. This contradicts \eqref{pair}. Thus the two pairs share an endpoint, so $v_j=u_h$ after possibly interchanging $j$ and $h$. Now $|q_j-q_h|=t_j+t_h$, so $a_j+a_h\ge3$. Both intervals have positive length, since a point projection has $a_j\le2-M$ for $j\ne i$. By \eqref{bpair} the two paths share an edge off $P$ at $v_j$.
	
	Root the tree at $v_j$. The two directions on $P$ and the common edge off $P$ define three branches $A,B,C$, joined in pairs by the three paths. For gaps joining $AB,AC,BC$, respectively, choose one of each type with largest $a_i$, denoting the maxima by $M\ge J\ge H$ after relabeling. Thus $J+H\ge3$. By \eqref{bpair} the two chosen paths entering $A$ agree for at least $L_A=\lfloor(M+J)/2\rfloor$ steps. Similarly define $L_B=\lfloor(M+H)/2\rfloor,\ L_C=\lfloor(J+H)/2\rfloor$. These three initial paths, called arms, have total length at least $M+J+H-1$.
	
	For each gap let $y_i$ be $l_i-d$ plus its two terminal depths. For the three types above, $y_i=a_i$. We need $\sum y_i\le6+\sum\text{terminal depths}-W$. Every edge contributes at least its weight to the depth sum. On an arm of length $r$, select further terminals following it to prescribed depths $1\le s_j\le r$. The excess on the arm is at least $r-1+\sum_j(s_j-1/2)$. Indeed with $b$ selected terminals still counted, the two chosen paths ensure excess at least $1+b$, except for a loss of one on chords with exactly $2+b$ terminals beyond. These counts are even and strictly decreasing, so at most $1+\lfloor p/2\rfloor$ losses occur for $p$ selected terminals. For any group following the arm to depth $r-1$ we may omit their half-unit deductions at cost one. Before the last edge the group is always present, so the range of $b$ has width at most the number of other terminals. Allow one more loss on the last edge.
	
	Consider a further gap with $a=y_i>0$. For type $AB$, comparison with the chosen $AC,BC$ gaps forces its ends along $A,B$ to depths at least $\lfloor(a+J)/2\rfloor,\lfloor(a+H)/2\rfloor$, respectively, by \eqref{bpair}. These bounds fit the arms since $a\le M$, and each may be raised to one. Their sum is at least $a+(J+H-2)/2$, hence at least $a+1$. This covers both deductions. The other two types follow by permutation.
	
	Any remaining gap $i$ with $a=y_i>0$ must meet both $A\cup B$ and $A\cup C$, since without a common branch all matching routes pass through the root and \eqref{pair} bounds the two $y$-values in sum by two, whereas $M,J\ge2$. Thus it meets $A$ but avoids $B,C$, so $a+H\le2$ and $a\le J-1$. In a minimum matching to the chosen $AB$ gap, the saving over routes through the root is twice the larger length shared by the route from the root to its $A$-terminal and the routes to the two new terminals. If tied, both lengths are at least $\lceil(a+M-2)/2\rceil\ge a$, which suffices. Otherwise the larger is at least $\lfloor(a+M)/2\rfloor\le L_A$, hence at least $a+1$ unless $M=J=a+1$. For this last group the length is at least $L_A-1=a$, so omit its deductions on $A$. The arms lose at most one unit in total length and at most $3+1$ in the excess count. Thus the excess is at least $\sum_i y_i-5$, as required.
	
	\medskip\noindent\emph{A component with one cycle.}
	It remains to treat form 1 with $A$ unicyclic and $B$ a tree, where each short gap on the cycle of $A$ is shorter than half its circumference. Let $c$ count the chords on this cycle, $S$ its total short gap length, and $L=S+c$. Project the $m$ terminals of $A$ to the cycle along their attached trees.
	
	At a cycle mark incident with $a$ cycle chords, suppose the attached tree including its root has $v$ marks and $b$ chords. Its $v-1-b$ short gaps and the $2-a$ incident cycle gaps leave $2v-2(v-1-b)-(2-a)=a+2b$ terminals. Deleting the $b$ chords from the attached tree leaves $b+1$ paths. Each path not containing the root is an off-cycle visit whose two terminals project to the root and form a pair of width zero. Assign the remaining $a$ occurrences to the $a$ incident cycle chords, one to each. Each cycle chord thus gives a pair of width one, measured on the cycle before folding. Every cycle mark occurs since it meets a chord.
	
	Suppose $m=6$. We sum \eqref{regular} over a perfect matching of the gaps. In $B$ the three visits form a path after contraction. Forbid the two terminal pairs of its leaf visits. Avoiding them ensures two crossings of each chord in $B$. Short bridges in either component are crossed at least once by parity.
	
	The projected terminals in $A$ form three groups, the $c$ pairs of width one and the $3-c$ coincident pairs. Since every cycle mark occurs, each intervening arc is empty or a single short gap of length less than $L/2$. Matching each group once to each other group crosses every chord bridge twice. Indeed, with just three visits each such bridge separates a single off-cycle visit or the only cycle visit from the rest. Thus it suffices to obtain arc distances totaling $S+2c-3$, since then $n+2(5-c)+2c-3\le6d+3$.
	
	Start by pairing across the three intervening arcs. Interchange the terminals within exactly two groups. These three matchings are pairwise edge-disjoint, since any two choices differ at two groups. Hence one avoids both forbidden pairs. An arc of length $p$ extended at one end by a chord gains one in distance unless $2p=L-1$, when it gains zero. For $c=1$ this suffices since no arc loses length. For $c=2$ at most one arc is exceptional, since the lengths sum to $L-2$. At least one chord pair is interchanged. If both are interchanged, their common arc can lose at most one and only if exceptional, when both other arcs gain one. Thus the gain is at least one.
	
	For $c=3$ let $X\ge x\ge y$ be the arc lengths. If $X\le x+y$, then $2p\le L-3$ for every arc. Each gains at least one even if extended at both ends, as needed. Otherwise $X=x+y+t$ with $t=1$ or $2$. On the path complementary to $X$, label the terminals $0,\ldots,5$ at positions $0,1,1+x,2+x,2+x+y,3+x+y$. Match $0$ to an allowed member of $\{3,4\}$, then match $1,2$ to the two remaining terminals. This is possible since the forbidden pairs are disjoint. Every path distance is at most $x+y+2\le L/2$, and their sum is $2(x+y)+5\ge S+3$. This settles $m=6$.
	
	\medskip\noindent\emph{Folding the cycle.}
	Let $m\ge8$. Subdivide each short gap on the cycle into unit edges. Map the cycle to a line by an integer function $f$ on the vertices changing by at most one per edge. The ends of a cycle chord may have the same image under $f$. Reattach the trees at the images of their roots. Distances can only decrease, so the proof of Lemma~\ref{trees} applies. Let $f_i$ be the image of the projection of terminal $i$. For a point or interval $I$ let $W(I)=\sum_i\dist(f_i,I)$. We shall use the bounds
	\begin{equation}\label{fold}
		W(\{x\})\ge S+2c-4,\qquad W([x,x+1])\ge S+2c-6\qquad(x\in\mathbb Z).
	\end{equation}
	Indeed, the required bridge traversals and the long gaps total $n-S+2(m-1-c)$. The paths to the first median cover in addition $W(\{x\})$, where $x$ is its projection. Unless the common class of the positive $z_i$ starts with a line edge, the excess bridge loads cover all but at most two units of $\sum z_i$, as in Lemma~\ref{trees}. Thus the first bound suffices for $n\le md-2m+8$. Otherwise the class is a branch $P$ starting with a line edge $I$. Since $\sum z_i\le |P|$ and $W(\{x\})-|P|=W(I)$, the second bound suffices.
	
	Suppose the first bound holds and the second falls short by at most two. If the result fails, $P$ exists and each column in $B$ has size at most two, since a larger branch contributes at least two extra traversals by parity. If $i,j$ lie on opposite sides of $I$ in different columns, their paths to the cycle are disjoint. Hence \eqref{regular} improves $z_i+z_j\le1$ by the shorter arc distance minus $|f_i-f_j|$. We call this difference the \emph{saving}. From the higher to the lower value a flat step counts once and a rise twice in the length minus the drop. The saving is the smaller count on the two arcs. We may prescribe any one or two disjoint such pairs in the matching of $P$. At least $m/2-2\ge2$ indices remain outside $P$, at least as many as inside. Thus the same Hall argument applies since every column has size at most two. In particular, of two pairs sharing an end across $I$, one is allowed.
	
	For $S=0$ choose a cycle vertex with an extra pair if possible, and any cycle vertex otherwise. Let $f$ be the distance from this vertex. Among the $2c$ chord ends and one such extra pair, if present, no value occurs more than four times. This proves \eqref{fold} unless $m=2c$, when the second bound can miss by at most two. In this case each site has two terminals. An interval containing 0 covers at most six terminals, as does one containing the maximum if $c$ is even. If at most one of $x$ and $x+1$ occurs among the $f_i$, at most four terminals have images in $[x,x+1]$. Every other terminal contributes at least one, so $W([x,x+1])\ge 2c-4>2c-6$. In the remaining cases take the sites at distances $x,x+1$ from the origin in opposite directions. Their distance is $\min(2x+1,c-2x-1)\ge2$. Of the two bijections between their terminal pairs one avoids common columns, since these forbid only a matching. The two savings cover the deficit.
	
	Let $S>0$. Retain all unit pairs and as few zero pairs as possible so that at least four pairs remain and each intervening arc is shorter than $L/2$. This is possible since all marks occur. If $t$ pairs remain, the $2t$ terminal occurrences in cyclic order determine $2t$ arcs. Such an arc may have length zero or greater than one. Choose one of these arcs as the axis. Assign sign $+$ to the next $t$ terminals and $-$ to the rest. For their signed sum $F$ of images, $W(\{x\})\ge F$ and $W([x,x+1])\ge F-t$, with an extra unit in the latter for each positive sign on the lower side or negative sign on the higher side. We seek $F\ge S+2c+t-6$. A deficit of at most two still ensures the first bound of \eqref{fold}, since $t\ge4$. In case of failure the number of signs on the wrong side plus the savings on any prescribed pairs must be less than the deficit.
	
	Arc $i$ runs from retained terminal $i$ to the next one. Write $w_i$ for its length and $e_i$ for the increment of $f$ along it. The partial sums of the signs on these arcs, starting at the axis, are $h_i=0,1,\ldots,t,t-1,\ldots,1$. Since $\sum e_i=0$,
	\begin{equation}\label{signed}
		\max F=\max\Big(-\sum_i h_i e_i\Big)=\min_{\ell=0,\ldots,t}\sum_i w_i|h_i-\ell|.
	\end{equation}
	Indeed, subtracting $\ell$ from each height gives the upper bound. At a weighted median $\ell$, at most half the length lies strictly above it and at most half below. Take $e_i=w_i$ below it and $e_i=-w_i$ above it. The remaining widths cover the imbalance, so integer increments of absolute value at most $w_i$ complete the sum to zero. Each is realized by unit or zero steps.
	
	For $t=4$ label the retained terminals $0,\ldots,7$ with successive lengths $(a,p,b,s,u,q,v,r)$, where $a,b,u,v$ are pair widths. Rotate so that $\Delta=r+s-p-q\ge0$, with arc $7$ of length $r$ as the axis. Since $2r,2s<L$, only levels $1,2,3$ are needed. Thus \eqref{signed} yields $\max(F-S)=\min\{2(s+b+u),c+\Delta,2(r+a+v)\}$, with target $2c-2$. If an outer term falls short, take it to be the first by symmetry. Then $s<a+v-1$, so $s=0,\ a=v=1$.
	
	For $c=2$ retain only the two unit pairs, one with two positive signs and the other with two negative signs. Since $b=u=s=0$, the successive arc lengths are $1,p+q,1,r$, with $S=p+q+r$ and $L=S+2$. With $t=2$ and the arc of length $r$ as the axis, the weights at levels zero, one and two in \eqref{signed} are $r,2,p+q$, respectively. As $p+q\le r<L/2$, level one is a weighted median. Hence $\max F=r+(p+q)=S$. For a maximizing choice, $W(\{x\})\ge F=S$ and $W([x,x+1])\ge F-2=S-2$ for every integer $x$, proving \eqref{fold} directly.
	
	Still assuming $s=0$ and $a=v=1$, let $c=3$ or $4$. By reflection we may take $b=1$. Take increments $(\alpha,-p,-1,0,-u,-q,\beta,r)$ with $\alpha+\beta=1+u-\Delta$. Since $0\le\Delta\le c-1$, take $\alpha,\beta\in\{0,1\}$ with $\alpha$ largest, or $(0,-1)$ if the sum is negative. Now $F=S+2c-4$, and $f_3=f_4$ forces one wrong sign. It suffices to find two pairs sharing an end across the cut with positive saving. For $\beta=-1$ use 0 with 5 and 6, by arc $0$ and reversed arc $6$. Otherwise, if 3 and 4 are lower, use both with 0, by arc $0$ and reversed arc $4$ if $u=1$, or reversed arc $6$ if $u=0$ (then $\beta=0$). If higher, use both with 7, by arc $6$ and reversed arc $2$.
	
	It remains that $c+\Delta<2c-2$, so $c=3,4$. For $c=3$ we have $\Delta=0$, and may rotate to $v=0$. For $c=4,\Delta=0$, any zero interval can be rotated to $s$, as above. Excluding the preceding case ensures $r\ge1$ and for $c=4$ also $s\ge1$. At level two take increments $(1,h,-1,-s,-1,g,v,r)$ with $h+g=1-v+s-r$. Maximizing $h$ under $|h|\le p,\ |g|\le q$ yields
	\[
	p+h=\min(2p,2s+1-v-\Delta),\qquad q-g=\min(2q,2r-1+v-\Delta).
	\]
	From $\{0,1\}$ to $\{4,5\}$ the forward arc length minus the drop is $p+h$ plus two if starting at 0. For the other arc it is $q-g$ plus two if ending at 4. For deficit one, $p+q\ge1$, so $04$ and one of $05,14$ save at least one. For deficit two, $c=4,\Delta=0$ and $p,q>0$, so all four save at least two when correctly placed. Two sharing an end survive one wrong sign.
	
	Now $t\ge5$. Take an arc between consecutive pairs as the axis and number the arcs modulo $2t$, starting with the axis as arc $0$. The positive terminals are $1,\ldots,t$. Let $s_i$ be the length of arc $2i$ (subscripts modulo $t$), and $H_\ell=\sum_{i=0}^{t-1}(|2\min(i,t-i)-\ell|-1)s_i$. The pair heights are the first $t$ terms of $1,1,3,3,5,5,\ldots$. Thus the deficit at a minimizing level in \eqref{signed} is
	\begin{equation}\label{losslevel}
		\sum_{\rm unit}(3-|h_i-\ell|)+(t-c)-6-H_\ell .
	\end{equation}
	Since $2s_0<L$, level zero is excluded. We choose the axis so that $H_2\ge0$. If a zero pair remains, the intervals on its two sides sum to at least $L/2$ by minimality. Any two such sums share an interval since $S<L$, so at most two zero pairs remain and they are consecutive. For one zero pair, try both neighboring intervals as axes. Their contributions to $H_2$ cancel in the sum of the trials, and every other interval is adjacent to at most one of them. For two zero pairs, let the three lengths be $a,b,e$ in order, with remaining sum $y$. Choose $b$ if $b+y\ge a+e$, and $a$ otherwise. Then $H_2\ge|b+y-a-e|$. In both cases heights zero and two carry at least $L/2$, so we need only levels one and two.
	
	If all pairs are unit pairs, start at a largest interval $X$. If $H_2<0$, then $a+b>X+s_2+s_{-2}$ for $a=s_1\ge b=s_{-1}$ after reflection. Move to $a$, where $H_2\ge a-X-s_2+b>0$. For odd $\ell$ we have $H_\ell\ge(\ell-1)s_0$ using the final axis. Also $H_4\ge X$ before a move and $H_4\ge3a+X-b-s_3\ge2a$ after it. For even $\ell\ge6$ at most two intervals contribute negatively, so $H_\ell\ge5s_0-2X\ge3$ since $2s_0>X$.
	
	In the sum over unit pairs in \eqref{losslevel}, positive terms occur only at heights $\ell\pm1$ for even $\ell$, totaling at most eight, or $\ell,\ell\pm2$ for odd $\ell$, totaling at most ten. This settles $\ell\ge5$. If all pairs have width one, the first five terms at levels one and two total seven and eight respectively, with later terms at most $-1$ and zero. Each zero pair replaces a term at height one or three by one. The first replacement has height one, reducing the totals by two and one respectively. Thus the deficit is at most two. With zero pairs, only a single such pair at level two can leave a deficit, then of one. At level one a loss forces $t=5$. At level three a loss of two needs all six positive terms and no negative term, hence $t=6$. At level four at most one is missing, and only for $t\ge6$.
	
	At level two, orient so that any single zero pair is on arc $2t-1$. Arcs $1,2t-3$ have increments $1,-1$. Hence from 1 to either $t+1,t+2$ both arcs have an upward step. For deficit two the reflected group from $t-1,t$ to $2t$ works as well. The groups are disjoint, so one survives a wrong sign and contains an allowed pair. At levels three and four with $t\ge7$ use the first group by arcs $1,2t-5$. For $t=6$ at level four use $1,2$ with 7 by arcs $3,7$. At level three a loss for $t=6$ forces $H_3=2(s_0+s_3)=2$, so 6 and 7 coincide. Use both with 1 if lower, or with 12 if higher, by the rises on arcs $1,11$ and falls on arcs $5,7$.
	
	Finally for $t=5$ at level one or three only one unit is missing. At level one $H_1=0$, so $s_2=s_{-2}=0$ and $e_1+e_9=S+3-2s_0\ge-1$ by $2s_0<L$. Choose $e_1\ge0$, with $e_7=-1$. At level three $s_0=1$, so $2s_0>X$ implies $X=1$. Here $e_1=1$ and $e_3+e_7=H_2-3\le0$, allowing $e_7\le0$. Thus arcs $1$ and $7$ ensure a positive saving from 1 to either 6 or 7. One pair is allowed, a contradiction.
	
	This proves \eqref{finite} in the remaining range $4\le k<2\,000$.
	
	\medskip\noindent\emph{Completion of the proof of Theorem~\ref{thm:large}.}
	
	Take $n\ge5000000$ and $k\ge4$. If $M_k(d)\ge n$, then \eqref{finite} holds, so its right-hand side is at least $n$. Conversely, if the right-hand side is at least $n$, the constructions give $M_k(d)\ge n$. Thus for $n>4d$ we may use this expression in \eqref{inverse}. The calculation in Section~\ref{sec:combine} gives the stated minimum for $n>4d$ and settles $n\le4d$ without an order restriction. This proves Theorem~\ref{thm:large} and completes the proof of Theorem~\ref{thm:construct}.\hfill$\square$
	
	\section{Discussion}
	
	The order condition in Theorem~\ref{thm:three} cannot be dropped. The cubic graph of order $20$ and diameter three listed as \texttt{C5xF4} in~\cite{DD} has the following Hamilton cycle in the numbering of its adjacency list.
	\[
	0,1,2,12,13,16,17,19,15,18,7,8,3,4,5,6,11,10,9,14,0.
	\]
	Thus $f(3,20)\le30<31$. Let $N$ be the least integer such that $f(3,n)=2n-9$ for every $n\ge N$. By this example and Theorem~\ref{thm:three}, we have $21\le N\le2905$. We pose the following question.
	\begin{problem}
		What is the exact value of $N$?
	\end{problem}
	
	For diameters at least four, the proof of Theorem~\ref{thm:large} gives the uniform bound $5000000$. We propose the following conjecture.
	\begin{conjecture}
		The formula in Theorem~\ref{thm:large} holds for every
		$n\ge8$ and $4\le d\le\lfloor n/2\rfloor$.
	\end{conjecture}
	\Needspace{13\baselineskip}
	\section*{Declarations}
	
	\noindent \textbf{Conflict~of~interest}:
	The authors declare that they have no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.
	
	\noindent \textbf{Data~availability}:
	Data sharing is not applicable to this paper as no datasets were generated or analyzed during the current study.
	
	\noindent \textbf{AI~usage}:
	The authors proved Lemma~\ref{lem:upper}. They used ChatGPT (OpenAI) to help develop and check the proofs of Theorems~\ref{thm:three} and~\ref{thm:large}. The authors independently verified all mathematical arguments, wrote the paper, and take full responsibility for its content.
	
	\Needspace{19\baselineskip}
	

\begin{thebibliography}{99}
		\small
		\setlength{\itemsep}{3pt}
		\bibitem{AGR}
		N. Alon, A. Gy\'arf\'as and M. Ruszink\'o,
		\href{https://web.math.princeton.edu/~nalon/PDFS/agr6.pdf}{Decreasing the diameter of bounded degree graphs},
		\emph{J. Graph Theory} \textbf{35} (2000), 161--172.
		
		\bibitem{DD}
		F. Comellas, \emph{Largest known (degree, diameter)-graphs},
		\href{https://web.mat.upc.edu/francesc.comellas/delta-d/desc_g/desc_g3.html}{diameter three}, entry \texttt{C5xF4},
		\href{https://web.mat.upc.edu/francesc.comellas/delta-d/desc_g/adjacencies/adjD3/C5xF4.grf}{adjacency list}.
		
		\bibitem{G}
		E. Grigorescu,
		\href{https://doi.org/10.1002/jgt.10122}{Decreasing the diameter of cycles},
		\emph{J. Graph Theory} \textbf{43} (2003), 299--303.
		
		\bibitem{Hall}
		P. Hall, \href{https://doi.org/10.1112/jlms/s1-10.37.26}{On representatives of subsets},
		\emph{J. London Math. Soc.} \textbf{10} (1935), 26--30.
		
		\bibitem{Wang}
		J.-J. Wang, T.-Y. Ho, D. Ferrero and T.-Y. Sung,
		\href{https://doi.org/10.1016/j.ins.2008.03.008}{Diameter variability of cycles and tori},
		\emph{Inform. Sci.} \textbf{178} (2008), 2960--2967.
		
		\bibitem{WX}
		Y.-Z. Wu and J.-M. Xu,
		Diameters of altered graphs,
		\emph{J. Math. Res. Exposition} \textbf{26} (2006), 502--508.
		
	\end{thebibliography}
\end{document}